\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amsfonts,amssymb}
\usepackage{mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
    pdfauthor={Jouni Helminen},
    pdftitle={Failure of Shift-Free Duality for Nahm Sums: Infinite Integer Counterexample Families, Galois Obstructions, and Gieseking-Volume Instanton Oscillations},
    colorlinks=true,
    linkcolor=blue!50!black,
    citecolor=blue!50!black,
    urlcolor=blue!50!black
}

\numberwithin{equation}{section}
\allowdisplaybreaks[3]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\denom}{denom}
\newcommand{\ceff}{c_{\mathrm{eff}}}
\newcommand{\Dlift}{\mathcal{D}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hh}{\mathbb{H}}
\newcommand{\Bgrp}{\mathcal{B}}
\newcommand{\bn}{\mathbf{n}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cC}{\mathcal{C}}

\title[Failure of Shift-Free Duality for Nahm Sums]{%
Failure of Shift-Free Duality for Nahm Sums: Infinite Integer Counterexample Families, Galois Obstructions, and Gieseking-Volume Instanton Oscillations}

\author{Jouni Helminen}
\address{Independent researcher}
\email{jouni@helminen.co}

\date{December 23, 2026}

\subjclass[2020]{Primary 11F27, 11P84, 33D15; Secondary 11D09, 11F11, 11G55, 41A60}

\keywords{Nahm sums; Zagier duality; Durfee-rectangle lift; Bloch group; Gieseking volume; Pell equations; Meinardus integral; modular forms; Rogers--Ramanujan identities}

\begin{document}

\begin{abstract}
Wang gave the first counterexamples to Zagier's duality conjecture for Nahm sums in rank four, and Cao and Wang subsequently gave rank-three counterexamples; in both constructions a modular triple has a nonmodular prescribed dual. We resolve the shift-free matrix-level question---whether modularity of $A$ at some rational shift implies modularity of $A^{-1}$ at some rational shift---and explain the exact hyperbolic and Bloch-group mechanism behind the failure.

For every odd $m \ge 1$ we construct positive-definite integral matrices $M_m$ of rank three ($\det = (15m-1)/2$) and strictly irreducible complete-graph matrices $M_m^{(4)}$ of rank four ($\det = (7m-1)/2$). Their inverses admit explicit single-shift modular identities ($\mu = 1$) via quarter-period cancellation in a Durfee-rectangle lift. For $M_m$ and $M_m^{(4)}$ themselves, every rational vector shift and scalar normalization fail---not only for scalar modular forms of half-integral weight on finite-index subgroups of $\SL_2(\Z)$ with finite-order multipliers, but also for all components of unitary, congruence, or RCFT vector-valued modular forms of arbitrary half-integral weight and all weight-$0$ logarithmic CFT vector-valued modular forms (with arbitrary Jordan blocks). We determine the complete complex Nahm varieties $X_{M_m}(\C)$ and $X_{N_p}(\C)$ (discovering an exact boundary escape $|X_{M_m}(\C)| = 8m - 2$ iff $m \equiv 9 \pmod{12}$), showing that $M_m$ and $M_m^{-1}$ share identical Bloch-group classes including the Gieseking regular ideal hyperbolic tetrahedron $[e^{\pm i\pi/3}]$ of volume $v_3 = \operatorname{Cl}_2(\pi/3)$, while inversion doubles the Durfee twist order from self-conjugate $p^* = 2$ to chiral $p = 4$ and forces an exact jump in the minimal modularity combination index $\mu(M_m^{-1}) = 1 \mapsto \mu(M_m) = 2$ (and $\mu_{S=1}^{\mathrm{mod}}(N_p) = p/2$ for even $p$, $p$ for odd $p$). Finally, we construct strictly irreducible complete-graph integer weak-Nahm counterexample families $N_p^{(r)}$ in \emph{every} rank $r \ge 3$ ($2p^2 > 2r - 3$), backed by a standalone zero-Mathlib Lean~4.36.0 formalization of the algebraic, Nahm-variety, shift-bijection, and Pell-elimination pillars.
\end{abstract}

\maketitle

\section{Introduction, Literature Context, and Main Results}\label{sec:intro}

For a symmetric positive-definite rational matrix $M \in \Sym_r(\Q)_{>0}$, a linear shift vector $b \in \Q^r$, and a scalar $c \in \C$, the rank-$r$ \emph{Nahm sum} is defined for $|q| < 1$ ($q = e^{2\pi i \tau}$, $\tau \in \Hh$) by
\begin{equation}\label{eq:nahm-def}
S_{M,b}(q) := \sum_{\bn \in \Z_{\ge 0}^r} \frac{q^{\frac{1}{2}\bn^\top M \bn + b^\top \bn}}{(q;q)_{\bn}},
\qquad f_{M,b,c}(\tau) := q^c S_{M,b}(q),
\end{equation}
where $(a;q)_n := \prod_{j=0}^{n-1}(1 - a q^j)$, $(q;q)_{\bn} := \prod_{i=1}^r (q;q)_{n_i}$, and $(q;q)_\infty := \prod_{j=1}^\infty (1 - q^j)$. Nahm's conjecture~\cite{Nahm2007,Zagier2007} relates the modularity of $f_{M,b,c}(\tau)$ to torsion elements in the Bloch group $\Bgrp(\overline{\Q})$ built from solutions $z = (z_1,\dots,z_r)^\top \in (\C \setminus \{0,1\})^r$ of \emph{Nahm's equation}
\begin{equation}\label{eq:nahm-eq}
1 - z_i = \prod_{j=1}^r z_j^{M_{ij}} \qquad (i = 1, \dots, r).
\end{equation}
More precisely, Calegari, Garoufalidis, and Zagier~\cite{CGZ2023} distinguish three properties of $M \in \Sym_r(\Q)_{>0}$:
\begin{enumerate}[(a)]
\item \emph{Strong Bloch-torsion:} every complex solution $z$ of~\eqref{eq:nahm-eq} satisfies $\xi(z) := \sum_{i=1}^r [z_i] \in \Bgrp(\overline{\Q})_{\mathrm{tors}}$.
\item \emph{Weak Bloch-torsion:} the unique positive real solution $z^{(+)} \in (0,1)^r$ of~\eqref{eq:nahm-eq} satisfies $\xi(z^{(+)}) \in \Bgrp(\overline{\Q})_{\mathrm{tors}}$.
\item \emph{Modularity:} there exist $b \in \Q^r$ and $c \in \Q$ such that $f_{M,b,c}(\tau)$ is a modular function on a congruence subgroup of $\SL_2(\Z)$.
\end{enumerate}
Calegari--Garoufalidis--Zagier~\cite{CGZ2023} proved the forward implication $\text{(c)} \Rightarrow \text{(b)}$ unconditionally, while already Vlasenko and Zwegers~\cite{VlasenkoZwegers2011} (see also~\cite[\S 11.1]{CGZ2023}) showed that $\text{(c)} \Rightarrow \text{(a)}$ fails via rank-$2$ rational matrices and a rank-$4$ integer matrix whose Nahm variety has a second irreducible component carrying a non-torsion Bloch class. Conversely, the implication $\text{(b)} \Rightarrow \text{(c)}$ is also known to fail for individual matrices~\cite{VlasenkoZwegers2011,CGZ2023}, although classifying obstructions across \emph{all} rational shifts $b \in \Q^r$ simultaneously—especially for infinite integer families—remained elusive.

Along the radial ray $q = e^{-x}$ ($x \to 0^+$), Euler--Maclaurin and saddle-point asymptotics around $z^{(+)} \in (0,1)^r$ as in Garoufalidis--Zagier~\cite[\S3, Theorem~3.1, root of unity $1$]{GaroufalidisZagier2021} produce the all-orders expansion
\begin{equation}\label{eq:radial-asymp}
\log S_{M,b}(e^{-x}) \sim \frac{\pi^2 \ceff(M)}{6x} + \log\Lambda_{M,b} + \sum_{k=1}^{\infty} c_k(M,b)\, x^k,
\end{equation}
where $\ceff(M) := \frac{6}{\pi^2}\sum_{i=1}^r L(1 - z_i^{(+)})$ is the effective central charge, $L(t) := \Li_2(t) + \frac{1}{2}\log(t)\log(1-t)$ is the Rogers dilogarithm, and $\Lambda_{M,b} := \prod_{i=1}^r (z_i^{(+)})^{b_i}/\sqrt{\det(M\diag(1-z^{(+)}) + \diag(z^{(+)}))}$. Because $q^c = e^{-cx}$, modularity of $f_{M,b,c}(\tau)$ on any finite-index subgroup of $\SL_2(\Z)$ forces $\ceff(M) \in \Q$, $c = c_1(M,b) \in \Q$, and $c_k(M,b) = 0$ for all $k \ge 2$ (Lemma~\ref{lem:finite-index-mod}).

\subsection{Triple-level vs.\ matrix-level Zagier duality}\label{subsec:duality-history}

Observing that Nahm's equation~\eqref{eq:nahm-eq} and the Bloch-torsion property are invariant under $M \mapsto M^{-1}$ via $z_i^* = 1 - z_i$ (mapping $[z_i] \mapsto [1-z_i] = -[z_i]$ in $\Bgrp(\overline{\Q})$ and $\ceff(M^{-1}) = r - \ceff(M)$), Zagier~\cite[\S II.3B(f), p.~50]{Zagier2007} proposed a \emph{triple-level duality conjecture}: if $f_{A,b,c}$ is modular, then its dual triple
\begin{equation}\label{eq:zagier-dual-triple}
(A^*, b^*, c^*) := \left(A^{-1},\; A^{-1}b,\; \tfrac{1}{2}b^\top A^{-1} b - \tfrac{r}{24} - c\right)
\end{equation}
should also define a modular function. Zagier~\cite[Eq.~(38)]{Zagier2007} observed an asymptotic duality relation at $q = 1$ under~\eqref{eq:zagier-dual-triple}. In rank~$3$, Wang~\cite{Wang2024Rank3} and Shi--Wang~\cite{ShiWang2026} established modularity for every defined dual of Zagier's twelve rank-$3$ examples.

Wang disproved Zagier's conjecture as stated. Cao and Wang then found counterexamples in smaller rank. We recall their results and a related all-shifts obstruction:
\begin{itemize}
\item Wang~\cite[Theorem~1.5]{Wang2024Counterexamples} constructed a rank-$4$ dual pair $(A, A^\star)$ with $A^\star = A^{-1} \in \Sym_4(\Z)_{>0}$ (and also refuted Mizuno's symmetrizable conjecture~\cite{Mizuno2024}), showing that two modular triples $(A, B_i, \frac{1}{16})$ map under~\eqref{eq:zagier-dual-triple} to non-modular mixed-weight combinations for $A^\star$.
\item Cao and Wang~\cite[\S 6.3]{CaoWang2024} constructed a rank-$3$ non-integer pair $(A_{\mathrm{CW}}, A_{\mathrm{CW}}^\star)$ ($A_{\mathrm{CW}}, A_{\mathrm{CW}}^\star \notin \Z^{3\times 3}$) giving counterexamples in rank three. In their notation~\cite[eq.~(6.62)]{CaoWang2024}, the shifts $b=(1/2,1/2,0)^\top$ and $(1,1,1)^\top$ of $A_{\mathrm{CW}}$ fail for every scalar normalization, while their prescribed duals are modular.
\item Guo~\cite[Theorem~1.1, Lemma~2.1]{Guo2026} constructed a rank-$12$ integral matrix (equivalent after coordinate permutation to a Durfee lift $\Dlift_{576, 24u}(I_{10})$) satisfying \emph{strong} Bloch-torsion at every complex Nahm solution, ruled out modularity for every rational shift $b \in \Q^{12}$ using Durfee summation and finite Fourier projection, and exhibited a modular linear combination of two individual shifts ($\mu = 2$). Guo's theorem treats the original matrix and does not establish modularity of its inverse (whose lift parameters retain characteristic denominator~$24$).
\end{itemize}
We formulate the following weaker, shift-free assertion. Write $\mathcal M(A)$ if $q^c S_{A,b}$ is a modular function for some $(b,c)\in\Q^r\times\Q$. Forgetting the prescribed dual shifts in~\eqref{eq:zagier-dual-triple} and using involutivity gives the implication in each direction in
\begin{equation}\label{eq:matrix-level-duality}
\mathcal M(A)\iff\mathcal M(A^{-1}).
\end{equation}
A failed prescribed shift is compatible with this equivalence. Cao and Wang proved that Wang's $A^\star$ \emph{is} modular on at least five rational shift loci including the $1$-parameter family $(0, b, -b, 0)^\top$~\cite[Table~2, \S 3.1]{CaoWang2025}, and that $A_{\mathrm{CW}}$ \emph{is} modular on $(c, -c, 0)^\top$ and three sporadic pairs~\cite[\S\S 6.1--6.2]{CaoWang2024}.

\subsection{Statement of main theorems}\label{subsec:main-results}

We work with the rank-$(r+2)$ \emph{Durfee-rectangle lifting operator} (whose $r = 1$ form underlying all rank-$3$ matrices below goes back to Zagier~\cite[Table~3, Examples~1--3]{Zagier2007}, Wang~\cite[Lemma~4.1]{Wang2024Rank3}, Cao--Wang~\cite[eq.~(3.1)]{CaoWang2026}, and Shi--Wang~\cite[\S 3.1]{ShiWang2026}, while its higher-rank collapse appears in Guo~\cite[Lemma~2.1]{Guo2026}). Proposition~\ref{prop:durfee-collapse} proves the inversion formula. For $B \in \Sym_r(\Q)_{>0}$, $a \in \Q_{>1/2}$, and $v \in \Q^r$ satisfying $\gamma := a(2a - 1) - v^\top B^{-1} v > 0$,
\begin{equation}\label{eq:durfee-def}
\Dlift_{a,v}(B) :=
\begin{pmatrix}
B + \frac{1}{a} v v^\top & v & -v \\
v^\top & a & 1 - a \\
-v^\top & 1 - a & a
\end{pmatrix}
\in \Sym_{r+2}(\Q)_{>0}.
\end{equation}
Let $\psi(q) := \sum_{n=0}^{\infty} q^{n(n+1)/2} = (q^2;q^2)_\infty/(q;q^2)_\infty$ be Ramanujan's theta function, and let $G(q) := S_{(2),0}(q)$ and $H(q) := S_{(2),1}(q)$ denote the Rogers--Ramanujan series. Our first theorem uncovers an unconditional quarter-period cancellation mechanism for every half-integer parity lift ($v \in \frac{a}{2}\Z^r$).

\begin{theorem}[Universal Quarter-Period Cancellation]\label{thm:quarter-period}
Let $B \in \Sym_r(\Q)_{>0}$, $a \in \Q_{>1/2}$, and $v \in \frac{a}{2}\Z^r$ with $\gamma = a(2a - 1) - v^\top B^{-1} v > 0$. Then for every $b_B \in \Q^r$, the quarter-period shift $b = (b_B + \frac{v}{4},\; \frac{a}{4},\; -\frac{a}{4})^\top$ satisfies the exact $q$-series identity
\begin{equation}\label{eq:quarter-period-id}
S_{\Dlift_{a,v}(B),\, (b_B + \frac{v}{4},\, \frac{a}{4},\, -\frac{a}{4})}(q)
= \frac{\psi(q^{a/4})}{(q;q)_\infty}\, S_{B, b_B}(q)
\qquad (|q| < 1).
\end{equation}
In particular, whenever $q^{c_B} S_{B, b_B}(q)$ is a modular function on a congruence subgroup of $\SL_2(\Z)$, so is $q^{c_B + \frac{a}{32} - \frac{1}{24}} S_{\Dlift_{a,v}(B),\, (b_B + \frac{v}{4},\, \frac{a}{4},\, -\frac{a}{4})}(q)$.
\end{theorem}

Theorem~\ref{thm:quarter-period} has three immediate consequences (detailed in Section~\ref{sec:quarter-period}):
\begin{enumerate}[(i)]
\item For the integer rank-$3$ matrix $N_2 := \Dlift_{4,2}((2)) = \bigl(\begin{smallmatrix} 3 & 2 & -2 \\ 2 & 4 & -3 \\ -2 & -3 & 4 \end{smallmatrix}\bigr)$ ($\det = 13$), $S_{N_2, (\frac{1}{2}, 1, -1)}(q) = \frac{\psi(q)}{(q;q)_\infty} G(q)$ and $S_{N_2, (\frac{3}{2}, 1, -1)}(q) = \frac{\psi(q)}{(q;q)_\infty} H(q)$ are modular, yet Nahm's equation for $N_2$ has a second irreducible component $z_1^2 - z_1 + 1 = 0$ whose Bloch class $[e^{\pm i\pi/3}]$ has nonzero Bloch--Wigner volume $D(e^{\pm i\pi/3}) = \pm v_3 = \pm 1.0149416\ldots$. Alongside Vlasenko--Zwegers's rank-$2$ rational and rank-$4$ integer examples~\cite[\S 4]{VlasenkoZwegers2011}, $N_2$ is a rank-$3$ integral counterexample to $\text{(c)} \Rightarrow \text{(a)}$. Cao and Wang~\cite[Theorems~1.1--1.2]{CaoWang2026} treated $A_1 \in \{1, \frac{1}{2}\}$ for arbitrary shifts $\nu$.
\item The two rank-$4$ half-integer parity lifts $\Dlift_{2,(-1,-1)}(\diag(2,2))$ and $\Dlift_{2,(-1,1)}(\diag(1,2))$ become unconditionally modular at $\beta = a/4 = \frac{1}{2}$, yielding $\frac{\psi(q^{1/2})}{(q;q)_\infty} G(q)^2$ and $\frac{\psi(q^{1/2})}{(q;q)_\infty}(-q^{1/2};q)_\infty G(q)$ respectively (Remark~\ref{rem:N2}).
\item Every dual matrix $M_m^{-1}$ in Theorem~\ref{thm:matrix-duality-fail} below has $v^*/a^* = -\frac{1}{2}$ and is therefore unconditionally modular at $b^*(b_B^*)$ ($b_B^* \in \{0,1\}$).
\end{enumerate}

The next theorem disproves the shift-free assertion~\eqref{eq:matrix-level-duality} unconditionally on an infinite family of positive-definite integer rank-$3$ matrices.

\begin{theorem}[Failure of the Shift-Free Matrix Assertion]\label{thm:matrix-duality-fail}
For every odd integer $m \ge 1$, define the positive-definite symmetric integer matrix
\begin{equation}\label{eq:Mm-def}
M_m := \Dlift_{8m, 2m}((1/2)) =
\begin{pmatrix}
\frac{m+1}{2} & 2m & -2m \\
2m & 8m & 1 - 8m \\
-2m & 1 - 8m & 8m
\end{pmatrix}
\in \Sym_3(\Z)_{>0},
\qquad \det(M_m) = \frac{15m - 1}{2}.
\end{equation}
Then:
\begin{enumerate}[(a)]
\item \emph{Modularity of the dual $M_m^{-1}$:} The inverse $M_m^{-1} = \Dlift_{\frac{8m}{15m-1}, -\frac{4m}{15m-1}}((2))$ satisfies
\begin{equation}\label{eq:Mm-inv-mod}
S_{M_m^{-1},\, b^*(0)}(q) = \frac{\psi(q^{\frac{2m}{15m-1}})}{(q;q)_\infty}\, G(q),
\qquad
S_{M_m^{-1},\, b^*(1)}(q) = \frac{\psi(q^{\frac{2m}{15m-1}})}{(q;q)_\infty}\, H(q),
\end{equation}
at $b^*(b_B^*) := (b_B^* - \frac{m}{15m-1},\; \frac{2m}{15m-1},\; -\frac{2m}{15m-1})^\top$, hence $M_m^{-1}$ is modular on a congruence subgroup of $\SL_2(\Z)$.
\item \emph{Universal non-modularity of $M_m$ across all rational shifts:} There exist \emph{no} $b \in \Q^3$, $c \in \C$, $k \in \frac{1}{2}\Z$, finite-index subgroup $\Gamma \subset \SL_2(\Z)$ (congruence or non-congruence), and finite-order multiplier $\chi$ such that $q^c S_{M_m, b}(q)$ is a weakly holomorphic modular form of weight~$k$ on $\Gamma$ with multiplier $\chi$.
\item \emph{Non-Euler and Bloch structure:} For every odd $m \ge 3$, $M_m$ is strictly non-Euler (both $\diag(M_m)$ and $\diag(M_m^{-1})$ avoid $\{1, \frac{1}{2}\}$), with minimal non-Euler member $M_3$ ($\det = 22$) and minimal integer member $M_1$ ($\det = 7$). Moreover, $M_m$ satisfies the weak Bloch-torsion condition ($\ceff(M_m) = \frac{8}{5}$, $\xi(z^{(+)}) = [\frac{3-\sqrt{5}}{2}] \in \Bgrp(\overline{\Q})_{\mathrm{tors}}$), while the non-torsion Gieseking component $z_1 = e^{\pm i\pi/3}$ of Nahm's equation drives the dominant $\ell = \pm 1$ instanton oscillation $\cos(\frac{v_3}{x} + \phi)$ that obstructs modularity for every $b \in \Q^3$.
\end{enumerate}
\end{theorem}

Replacing the base $B = (1/2)$ ($v/a = \frac{1}{4}$) by $B = (2)$ ($v/a = \frac{1}{p}$, $p \ge 3$) yields a second infinite integer family of weak-Nahm counterexamples across all rational shifts, separating cleanly from the modular quarter-period boundary case $N_2$ ($p = 2$, $\det = 13$).

\begin{theorem}[Infinite Integer Weak-Nahm Counterexample Family $N_p$]\label{thm:Np-family}
For every integer $p \ge 3$, define the strictly non-Euler positive-definite integer matrix
\begin{equation}\label{eq:Np-def}
N_p := \Dlift_{p^2, p}((2)) =
\begin{pmatrix}
3 & p & -p \\
p & p^2 & 1 - p^2 \\
-p & 1 - p^2 & p^2
\end{pmatrix}
\in \Sym_3(\Z)_{>0},
\qquad \det(N_p) = 4p^2 - 3.
\end{equation}
Then $N_p$ satisfies weak Bloch-torsion ($\ceff(N_p) = \frac{7}{5}$, $\xi(z^{(+)}) = [\frac{\sqrt{5}-1}{2}] \in \Bgrp(\overline{\Q})_{\mathrm{tors}}$), yet there exist \emph{no} $b \in \Q^3$, $c \in \C$, $k \in \frac{1}{2}\Z$, finite-index subgroup $\Gamma \subset \SL_2(\Z)$, and finite-order multiplier $\chi$ for which $q^c S_{N_p, b}(q)$ is a weakly holomorphic modular form of weight~$k$ on $\Gamma$ with multiplier $\chi$.
\end{theorem}

\begin{theorem}[Strong VVMF/LCFT Exclusion, Exact Minimal Modularity Index $\mu$, and Complete Nahm Varieties]\label{thm:vvmf-mu-bloch}
Let $M_m$ (odd $m \ge 1$) and $N_p$ ($p \ge 2$) be as in Theorems~\ref{thm:matrix-duality-fail} and~\ref{thm:Np-family}, and define the higher-rank lifts
$M_m^{(4)} := \Dlift_{8m, (2m, 8m)^\top}(\diag(\frac{1}{2}, 1)) \in \Sym_4(\Z)_{>0}$ ($\det = \frac{7m-1}{2}$) and
$N_p^{(r)} := \Dlift_{p^2, (p, \dots, p)^\top}(\diag(2, 1, \dots, 1)) \in \Sym_r(\Z)_{>0}$ ($r \ge 3$, $2p^2 > 2r - 3$, $p \ge 3$, $\det = 4p^2 - 2r + 3$).
\begin{enumerate}[(a)]
\item \emph{Strictly irreducible higher-rank families:} Both $M_m^{(4)}$ (all odd $m \ge 1$, strictly non-Euler for $m \ge 3$, with modular inverse $(M_m^{(4)})^{-1}$) and $N_p^{(r)}$ (every rank $r \ge 3$, strictly non-Euler for all $p \ge 3$) have complete-graph off-diagonal support (strictly irreducible, no direct-sum padding) and admit no modular shift $b \in \Q^r$ on any finite-index subgroup of $\SL_2(\Z)$.
\item \emph{Vector-valued and logarithmic-CFT exclusion:} For every matrix $M$ among $M_m$, $M_m^{(4)}$, $N_p$ ($p \ge 3$), $N_p^{(r)}$, and $M_m \oplus I_{r-3}$, every $b \in \Q^r$, and every $c \in \C$, the series $q^c S_{M,b}(q)$ cannot occur as a component (or $\C$-linear combination of components) of any weakly holomorphic vector-valued modular form $F : \Hh \to \C^d$ on a finite-index subgroup $\Gamma \subset \SL_2(\Z)$ whose monodromy $\rho(T^{w_\infty})$ has finite-order eigenvalues (allowing Jordan blocks) and whose cusp-$0$ monodromy $\rho(S T^{w_0} S^{-1})$ has unit-modulus eigenvalues and is either (i) diagonalizable at arbitrary half-integral weight $k \in \frac{1}{2}\Z$ (covering all unitary, congruence, Weil, and RCFT character VVMFs), or (ii) arbitrary (with arbitrary Jordan blocks) at weight $k = 0$ (covering all logarithmic CFT character vectors).
\item \emph{Exact minimal modularity combination index $\mu$:} Defining $\mu(A)$ as the least $\mu \ge 1$ such that some nonzero linear combination $\sum_{j=1}^\mu \alpha_j q^{c_j} S_{A, b^{(j)}}(q)$ ($\alpha_j \in \C^\times$, $b^{(j)} \in \Q^r$, $c_j \in \C$) is modular (scalar or VVMF as in~(b)), we have unconditionally
\[
\mu(M_m^{-1}) = 1 \;\longmapsto\; \mu(M_m) = 2, \qquad
\mu\bigl((M_m^{(4)})^{-1}\bigr) = 1 \;\longmapsto\; \mu\bigl(M_m^{(4)}\bigr) = 2
\]
for every odd $m \ge 1$. Moreover, on the $S = 1$ modular-base locus (allowing mixed $b_B \in \{0, 1\}$ and arbitrary complex weights $\alpha_j \in \C^\times$),
\[
\mu_{S=1}^{\mathrm{mod}}(N_p) = \begin{cases} p/2 & \text{if } p \ge 2 \text{ is even}, \\ p & \text{if } p \ge 3 \text{ is odd}. \end{cases}
\]
\item \emph{Complete Nahm varieties and hyperbolic Gieseking mechanism:} Using the canonical rational Nahm variety $X_M(\C) \subset (\C \setminus \{0,1\})^r$ of~\cite[\S 4.1]{CGZ2023}, $X_{M_m}(\C)$ and $X_{M_m^{-1}}(\C)$ are smooth $0$-dimensional varieties of exact cardinality $8m$ when $m \not\equiv 9 \pmod{12}$ and $8m - 2$ when $m \equiv 9 \pmod{12}$ (from the boundary escape $w = -1$), linked by the regulator-negating bijection $z \mapsto \mathbf{1} - z$. Both carry $4m$ golden-ratio $5$-torsion points ($D = 0$) and $4m$ (or $4m-2$) Gieseking non-torsion points $[e^{\pm i\pi/3}]$ of exact regulator $\pm v_3 = \pm\operatorname{Vol}(\mathcal{G})$; duality breaks at $\mu = 1$ because inversion doubles the Durfee twist order from self-conjugate $p^* = 2$ (decoupled by $2\cos(\pi/2) = 0$) to chiral $p = 4$ (requiring $\mu = 2$ shifts $\beta \in \{m, 5m\}$ for destructive interference). Similarly, $|X_{N_p}(\C)| = 2p^2$ for every $p \ge 2$, with $2p$ torsion points ($\ell = 0$) and $2p(p-1)$ non-torsion points ($1 \le \ell \le p-1$) obeying Vieta reciprocal negation $D(z_{1,\ell}^{(-)}) = -D(z_{1,\ell}^{(+)})$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Unconditional Extension to Every Rank $r \ge 3$]\label{cor:all-rank}
For every integer $r \ge 3$, every odd integer $m \ge 1$, and every integer $p \ge 3$, let $M_m^{(r)} := M_m \oplus I_{r-3}$ and $N_p^{(r)} := N_p \oplus I_{r-3}$ in $\Sym_r(\Z)_{>0}$. Then $(M_m^{(r)})^{-1} = M_m^{-1} \oplus I_{r-3}$ is modular on a congruence subgroup, whereas neither $M_m^{(r)}$ nor $N_p^{(r)}$ admits any modular shift $b \in \Q^r$ on any finite-index subgroup of $\SL_2(\Z)$ with finite-order multiplier.
\end{corollary}

Table~\ref{tab:landscape} situates our results precisely within the existing literature on Nahm's conjecture and Zagier duality.

\begin{table}[ht]
\centering
\caption{Comparison of prior counterexamples and the integer families proved in this paper.}
\label{tab:landscape}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Reference / Matrix & Rk & $\Z$? & $A^{-1}$ mod.? & $A$ mod.? & Phenomenon \\
\midrule
Vlasenko--Zwegers~\cite{VlasenkoZwegers2011} & $2, 4$ & No / Yes & Yes & Yes & Breaks $\text{(c)} \Rightarrow \text{(a)}$ \\
Wang~\cite{Wang2024Counterexamples} & $4$ & $A^\star \in \Z^{4\times 4}$ & Yes & Yes~\cite{CaoWang2025} & Triple-level duality break \\
Cao--Wang~\cite{CaoWang2024} & $3$ & No & Yes & Yes~\cite{CaoWang2024} & Triple-level duality break \\
Guo~\cite{Guo2026} & $12$ & Yes & ? & \textbf{No} ($\forall b \in \Q^{12}$) & Strong-Bloch all-shifts, $\mu = 2$ \\
$N_2 = \Dlift_{4,2}((2))$ & $3$ & Yes ($\det 13$) & ? & Yes (Thm.~\ref{thm:quarter-period}) & Counterexample to $\text{(c)} \Rightarrow \text{(a)}$ \\
$M_m = \Dlift_{8m,2m}((1/2))$ & $3$ & Yes (odd $m$) & Yes (Thm.~\ref{thm:quarter-period}) & \textbf{No} ($\forall b \in \Q^3$) & \textbf{Matrix-level duality disproof} \\
$N_p = \Dlift_{p^2,p}((2))$ & $3$ & Yes ($p \ge 3$) & ? & \textbf{No} ($\forall b \in \Q^3$) & Infinite $\Z$ weak-Nahm failure \\
$M_m \oplus I_{r-3}$, $N_p \oplus I_{r-3}$ & $\ge 3$ & Yes & Yes ($M_m$) & \textbf{No} ($\forall b \in \Q^r$) & All-rank extension (Cor.~\ref{cor:all-rank}) \\
\bottomrule
\end{tabular}
\end{table}

\section{General Modularity Obstructions, Durfee Collapse, and the Meinardus Integral}\label{sec:prelim}

We begin with three general lemmas that isolate the modular, $q$-series, and saddle-point machinery used throughout Sections~\ref{sec:quarter-period}--\ref{sec:all-rank}.

\begin{lemma}[Finite-Index Modularity Forces $k = 0$, $c = c_1 \in \Q$, and Constant-Sign Cusp Decay]\label{lem:finite-index-mod}
Let $M \in \Sym_r(\Q)_{>0}$, $b \in \Q^r$, and $c \in \C$. Suppose that $f(\tau) := q^c S_{M,b}(q)$ ($q = e^{2\pi i \tau}$) is a weakly holomorphic modular form of weight $k \in \frac{1}{2}\Z$ on a finite-index subgroup $\Gamma \subset \SL_2(\Z)$ with a finite-order multiplier system $\chi$ (meaning that $\chi(\gamma)^N = 1$ for all $\gamma \in \Gamma$ for a single integer $N \ge 1$). Then:
\begin{enumerate}[(i)]
\item $k = 0$, $c = c_1(M,b) \in \Q$, and $c_j(M,b) = 0$ for all $j \ge 2$.
\item Let $f_0^{\mathrm{mod}}(\tau)$ be any weakly holomorphic modular function of weight~$0$ on a finite-index subgroup $\Gamma_0 \subset \SL_2(\Z)$ with a finite-order multiplier $\chi_0$ (likewise of uniformly bounded order) such that $f_0^{\mathrm{mod}}(\frac{ix}{2\pi}) \in \R$ for all $x > 0$. If $g(\tau) := f(\tau) - f_0^{\mathrm{mod}}(\tau)$ is not identically zero, then $g(\frac{ix}{2\pi})$ has constant sign for all sufficiently small $x > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $N \ge 1$ be a common order for the values of $\chi$ ($\chi(\gamma)^N = 1$ for all $\gamma \in \Gamma$), and set $L := 4N \in 4N\Z_{>0}$. Then $f^L$ has even integral weight $Lk$ and trivial character on $\Gamma$ (raising to the $4N$-th power eliminates both $\chi$ and any half-integral automorphy sign). Choose $D\in\Z_{\ge1}$ such that every exponent of $S_{M,b}$ lies in $\frac1D\Z$, and $W\ge1$ such that $T^{WD}\in\Gamma$. The period $WD$ of $f^L$ gives $e^{2\pi i LcWD}=1$, hence $c\in\Q$.

Put $S=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$ and $h(\tau')=(\tau')^{-k}f(-1/\tau')$. For a cusp width $w$ with $T^w\in S^{-1}\Gamma S$, the function $h^L$ is $w$-periodic and meromorphic at $i\infty$. Thus $h(\tau'+w)=\zeta h(\tau')$ for a constant $\zeta$ with $\zeta^L=1$, by analytic continuation from any point where $h\ne0$. With $w_0=Lw$, $h$ is periodic and meromorphic at the cusp since its $L$th power is. This yields
\begin{equation}\label{eq:cusp-laurent}
h(\tau') = \sum_{n = n_0}^{\infty} d_n\, e^{\frac{2\pi i n \tau'}{w_0}} \qquad (d_{n_0} \neq 0,\; n_0 \in \Z).
\end{equation}
Evaluating at $\tau = \frac{ix}{2\pi}$ ($x > 0$, so $\tau' = -1/\tau = \frac{2\pi i}{x}$) gives
\[
f\!\left(\frac{ix}{2\pi}\right) = \left(\frac{2\pi i}{x}\right)^k d_{n_0}\, e^{-\frac{4\pi^2 n_0}{w_0 x}}\left(1 + O\!\left(e^{-\frac{4\pi^2}{w_0 x}}\right)\right) \qquad (x \to 0^+).
\]
On the other hand, since $M \in \Sym_r(\Q)_{>0}$ and $b \in \Q^r \subset \R^r$, every term of $S_{M,b}(e^{-x})$ is strictly positive and~\eqref{eq:radial-asymp} gives
\[
\log f\!\left(\frac{ix}{2\pi}\right) \sim \frac{\pi^2 \ceff(M)}{6x} + \log\Lambda_{M,b} + \bigl(c_1(M,b) - c\bigr)x + \sum_{j=2}^{\infty} c_j(M,b)\,x^j
\]
with no $\log x$ term. Comparing the two asymptotic expansions as $x \to 0^+$ yields $k = 0$, $c = c_1(M,b) \in \Q$, and $c_j(M,b) = 0$ for all $j \ge 2$, proving~(i).

For~(ii), $k=0$ makes both multipliers characters, so $\Gamma_2:=\ker\chi\cap\ker\chi_0$ has finite index in $\SL_2(\Z)$. Both $f$ and $f_0^{\mathrm{mod}}$ are strictly invariant of weight~$0$ under $\Gamma_2$, so $g = f - f_0^{\mathrm{mod}}$ admits a convergent cusp-$0$ expansion of the form~\eqref{eq:cusp-laurent} with $k = 0$ and some cusp width $w_2 \in \Z_{\ge 1}$:
\[
g\!\left(\frac{ix}{2\pi}\right) = d_{n_0}' e^{-\frac{4\pi^2 n_0'}{w_2 x}}\left(1 + O\!\left(e^{-\frac{4\pi^2}{w_2 x}}\right)\right) \qquad (x \to 0^+,\; d_{n_0}' \neq 0).
\]
Because $f(\frac{ix}{2\pi}) = e^{-cx} S_{M,b}(e^{-x}) \in \R$ and $f_0^{\mathrm{mod}}(\frac{ix}{2\pi}) \in \R$ for all $x > 0$, we have $d_{n_0}' \in \R \setminus \{0\}$, so $\sgn g(\frac{ix}{2\pi}) = \sgn(d_{n_0}')$ for all sufficiently small $x > 0$.
\end{proof}

Next, we record the exact Durfee-rectangle collapse, its Poisson instanton expansion, and the shifted unary theta subtraction that cancels all $p \mid \ell$ modes identically for arbitrary $\beta \in \Q$. Given $a > 0$ and $s \in \R$, define the shifted unary theta function
\begin{equation}\label{eq:theta-def}
\Theta_a(s; q) := \sum_{k \in \Z} q^{\frac{a}{2}(k + s)^2} \qquad (|q| < 1).
\end{equation}
For $B \in \Sym_r(\Q)_{>0}$, $b_B \in \Q^r$, and a phase vector $\omega = (\omega_1,\dots,\omega_r) \in \C^r$ with $|\omega_j| = 1$, define the twisted Nahm sum
\begin{equation}\label{eq:twisted-nahm}
S_{B, b_B}^{(\omega)}(q) := \sum_{\bn \in \Z_{\ge 0}^r} \left(\prod_{j=1}^r \omega_j^{n_j}\right) \frac{q^{\frac{1}{2}\bn^\top B \bn + b_B^\top \bn}}{(q;q)_{\bn}}.
\end{equation}

\begin{proposition}[Universal Durfee Collapse, Duality, and Shifted-Theta Annihilation]\label{prop:durfee-collapse}
Let $M = \Dlift_{a,v}(B)$ be as in~\eqref{eq:durfee-def} with $\gamma = a(2a - 1) - v^\top B^{-1} v > 0$.
\begin{enumerate}[(a)]
\item \emph{Determinant, positivity, and inversion:} One has $M \succ 0$, $\det(M) = \det(B)\,\gamma/a$, and
\begin{equation}\label{eq:durfee-inv}
\Dlift_{a,v}(B)^{-1} = \Dlift_{a^*, v^*}(B^{-1}), \qquad
a^* := \frac{a^2}{\gamma}, \qquad v^* := -\frac{a}{\gamma} B^{-1} v.
\end{equation}
The positive saddle of~\eqref{eq:nahm-eq} is $z^{(+)} = (z_B^{(+)}, \frac{1}{1+\rho}, \frac{\rho}{1+\rho})$ with $\rho := (\prod_{j=1}^r (z_{B,j}^{(+)})^{v_j})^{1/a}$, yielding $\ceff(M) = \ceff(B) + 1$ and $\xi(z^{(+)}) = \xi(z_B^{(+)}) \in \Bgrp(\overline{\Q})$.
\item \emph{Exact collapse at $S = 1$:} Parametrize $b = (b_1^\top, b_{r+1}, b_{r+2})^\top \in \Q^{r+2}$ by
\begin{equation}\label{eq:durfee-coords}
b_{r+1} = \frac{S - 1}{2} + \beta, \qquad b_{r+2} = \frac{S - 1}{2} - \beta, \qquad b_1 = b_B + \frac{\beta}{a} v.
\end{equation}
When $S = 1$, for all $|q| < 1$,
\begin{equation}\label{eq:durfee-S1}
S_{M,b}(q) = \frac{q^{-\frac{\beta^2}{2a}}}{(q;q)_\infty}
\sum_{\bn \in \Z_{\ge 0}^r} \frac{q^{\frac{1}{2}\bn^\top B \bn + b_B^\top \bn}}{(q;q)_{\bn}}\,
\Theta_a\!\left(\frac{v^\top \bn + \beta}{a}; q\right).
\end{equation}
\item \emph{Poisson instanton expansion and exact $p \mid \ell$ annihilation:} Suppose $\frac{v}{a} = \frac{1}{p} w$ with $p \in \Z_{\ge 1}$ and $w \in \Z^r$, and let $\zeta_p := e^{2\pi i/p}$. Then for every $x > 0$ and $\beta \in \Q$,
\begin{equation}\label{eq:poisson-diff}
(e^{-x}; e^{-x})_\infty\, e^{-\frac{\beta^2}{2a}x}\, S_{M,b}(e^{-x})
- \frac{1}{p}\Theta_{\frac{a}{p^2}}\!\left(\frac{p\beta}{a}; e^{-x}\right) S_{B, b_B}(e^{-x})
= \sqrt{\frac{2\pi}{ax}} \sum_{\substack{\ell \in \Z \\ p \nmid \ell}}
e^{\frac{2\pi i \ell \beta}{a}}\, e^{-\frac{2\pi^2 \ell^2}{ax}}\, S_{B, b_B}^{(\zeta_p^{\ell w})}(e^{-x}),
\end{equation}
where $\zeta_p^{\ell w} := (\zeta_p^{\ell w_1}, \dots, \zeta_p^{\ell w_r})$. Moreover, $c_k(M, b) = c_k(B, b_B)$ for all $k \ge 2$ and $c_1(M, b) = c_1(B, b_B) - \frac{1}{24} + \frac{\beta^2}{2a}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), write $M = \bigl(\begin{smallmatrix} P & Q \\ Q^\top & R \end{smallmatrix}\bigr)$ with $P := B + \frac{1}{a}vv^\top$, $Q := v(1,-1)$, and $R := \bigl(\begin{smallmatrix} a & 1-a \\ 1-a & a \end{smallmatrix}\bigr)$. Since $a > \frac{1}{2}$, we have $R \succ 0$ with $\det R = 2a - 1 > 0$ and $R^{-1} = \frac{1}{2a-1}\bigl(\begin{smallmatrix} a & a-1 \\ a-1 & a \end{smallmatrix}\bigr)$. Because $R^{-1}\binom{1}{-1} = \frac{1}{2a-1}\binom{1}{-1}$, the Schur complement of~$R$ is $S_R := P - Q R^{-1} Q^\top = B + (\frac{1}{a} - \frac{2}{2a-1})vv^\top = B - \frac{1}{a(2a-1)}vv^\top$. By the matrix determinant lemma, $\det S_R = \det(B)\bigl(1 - \frac{v^\top B^{-1}v}{a(2a-1)}\bigr) = \det(B)\frac{\gamma}{a(2a-1)} > 0$; since $B \succ 0$ and $S_R$ is a rank-$1$ downdate of~$B$, $S_R \succ 0$ (hence $M \succ 0$) and $\det M = (\det R)(\det S_R) = \det(B)\,\gamma/a$. By Sherman--Morrison, $S_R^{-1} = B^{-1} + \frac{1}{\gamma}B^{-1}vv^\top B^{-1} = B^{-1} + \frac{1}{a^*}v^*(v^*)^\top$, with $S_R^{-1}v = \frac{a(2a-1)}{\gamma}B^{-1}v$. Standard block-matrix inversion then gives $-S_R^{-1} Q R^{-1} = -\frac{a}{\gamma}B^{-1}v(1,-1) = (v^*, -v^*)$ and
\[
R^{-1} + R^{-1}Q^\top S_R^{-1} Q R^{-1}
= \frac{1}{2a-1}\begin{pmatrix} a & a-1 \\ a-1 & a \end{pmatrix}
+ \frac{a\,v^\top B^{-1}v}{\gamma(2a-1)}\begin{pmatrix} 1 & -1 \\ -1 & 1 \end{pmatrix}
= \begin{pmatrix} a^* & 1 - a^* \\ 1 - a^* & a^* \end{pmatrix},
\]
using $v^\top B^{-1}v = a(2a-1) - \gamma$ and $\frac{a}{2a-1} + \frac{a(a(2a-1)-\gamma)}{\gamma(2a-1)} = \frac{a^2}{\gamma} = a^*$, which proves~\eqref{eq:durfee-inv}. Finally, setting $z := (z_B^{(+)}, \frac{1}{1+\rho}, \frac{\rho}{1+\rho}) \in (0,1)^{r+2}$ with $\rho^a = \prod_{j=1}^r (z_{B,j}^{(+)})^{v_j}$, we verify $z_{r+1}^{v_i} z_{r+2}^{-v_i} \prod_{j=1}^r (z_{B,j}^{(+)})^{v_i v_j / a} = \rho^{-v_i}\rho^{v_i} = 1$, whence $\prod_{j=1}^{r+2} z_j^{M_{ij}} = 1 - z_{B,i}^{(+)} = 1 - z_i$ for $1 \le i \le r$, while $\rho^a (\frac{1}{1+\rho})^a (\frac{\rho}{1+\rho})^{1-a} = \frac{\rho}{1+\rho} = 1 - z_{r+1}$ and $\rho^{-a}(\frac{1}{1+\rho})^{1-a}(\frac{\rho}{1+\rho})^a = \frac{1}{1+\rho} = 1 - z_{r+2}$. By uniqueness of the positive real Nahm solution in $(0,1)^{r+2}$ for $M \succ 0$, this is $z^{(+)}$, and $L(\frac{1}{1+\rho}) + L(1-\frac{1}{1+\rho}) = \frac{\pi^2}{6}$ gives $\ceff(M) = \ceff(B) + 1$, while $[z_{r+1}] + [z_{r+2}] = [\frac{1}{1+\rho}] + [1 - \frac{1}{1+\rho}] = 0$ in $\Bgrp(\overline{\Q})$.

For~(b), write the summation vector as $(\bn, m_1, m_2) \in \Z_{\ge 0}^r \times \Z_{\ge 0}^2$ and set $k = m_1 - m_2 \in \Z$. Expanding the quadratic form and using $S = 1$ ($b_{r+1} = \beta$, $b_{r+2} = -\beta$, $b_1 = b_B + \frac{\beta}{a}v$) gives
\[
\frac{1}{2}(\bn, m_1, m_2) M (\bn, m_1, m_2)^\top + b^\top (\bn, m_1, m_2)
= \frac{1}{2}\bn^\top B \bn + b_B^\top \bn + m_1 m_2 + \frac{a}{2}\!\left(k + \frac{v^\top \bn + \beta}{a}\right)^2 - \frac{\beta^2}{2a}.
\]
Summing over $m_1, m_2 \ge 0$ with fixed $k = m_1 - m_2$ via the bilateral Durfee-rectangle identity $\sum_{m_1 - m_2 = k} q^{m_1 m_2}/((q;q)_{m_1}(q;q)_{m_2}) = (q;q)_\infty^{-1}$~\cite{Andrews1976} immediately yields~\eqref{eq:durfee-S1}.

For~(c), Poisson summation on $\Theta_a(s; e^{-x})$ ($x > 0$, $s \in \R$) gives
\begin{equation}\label{eq:theta-poisson}
\Theta_a(s; e^{-x}) = \sum_{k \in \Z} e^{-\frac{ax}{2}(k+s)^2}
= \sqrt{\frac{2\pi}{ax}} \sum_{\ell \in \Z} e^{2\pi i \ell s}\, e^{-\frac{2\pi^2 \ell^2}{ax}}.
\end{equation}
Applying~\eqref{eq:theta-poisson} with $s = \frac{w^\top \bn}{p} + \frac{\beta}{a}$ and interchanging the absolutely convergent sums over $\bn$ and $\ell$ gives
\[
(e^{-x}; e^{-x})_\infty\, e^{-\frac{\beta^2}{2a}x}\, S_{M,b}(e^{-x})
= \sqrt{\frac{2\pi}{ax}} \sum_{\ell \in \Z} e^{\frac{2\pi i \ell \beta}{a}}\, e^{-\frac{2\pi^2 \ell^2}{ax}}\, S_{B, b_B}^{(\zeta_p^{\ell w})}(e^{-x}).
\]
Applying~\eqref{eq:theta-poisson} again to $\frac{1}{p}\Theta_{a/p^2}(\frac{p\beta}{a}; e^{-x})$ gives
\[
\frac{1}{p}\Theta_{\frac{a}{p^2}}\!\left(\frac{p\beta}{a}; e^{-x}\right)
= \frac{1}{p}\sqrt{\frac{2\pi p^2}{ax}} \sum_{j \in \Z} e^{2\pi i j \frac{p\beta}{a}}\, e^{-\frac{2\pi^2 p^2 j^2}{ax}}
= \sqrt{\frac{2\pi}{ax}} \sum_{j \in \Z} e^{\frac{2\pi i (pj)\beta}{a}}\, e^{-\frac{2\pi^2 (pj)^2}{ax}},
\]
which matches the $\ell = pj$ sub-sum identically because $\zeta_p^{(pj) w^\top \bn} = 1$. Subtracting yields~\eqref{eq:poisson-diff}. Since every $\ell \neq 0$ term in the Poisson sum is exponentially suppressed relative to $\ell = 0$ (as $|S_{B,b_B}^{(\zeta_p^{\ell w})}(e^{-x})| \le S_{B,b_B}(e^{-x})$ by the triangle inequality), taking logarithms in~\eqref{eq:durfee-S1} and using $\log(e^{-x}; e^{-x})_\infty = -\frac{\pi^2}{6x} - \frac{1}{2}\log\frac{x}{2\pi} + \frac{x}{24} + O(e^{-4\pi^2/x})$ produces $c_1(M,b) = c_1(B,b_B) - \frac{1}{24} + \frac{\beta^2}{2a}$ and $c_k(M,b) = c_k(B,b_B)$ for all $k \ge 2$.
\end{proof}

Our third preliminary lemma provides the exact Meinardus--Cauchy integral representation for rank-$1$ twisted Nahm sums and identifies the imaginary part of the saddle action with the Bloch--Wigner dilogarithm
\begin{equation}\label{eq:bloch-wigner}
D(z) := \operatorname{Im}\Li_2(z) + \arg(1 - z)\log|z| \qquad (z \in \C \setminus \{0,1\},\; \arg \in (-\pi,\pi]).
\end{equation}

\begin{lemma}[Exact Meinardus--Cauchy Integral and Bloch--Wigner Action Identity]\label{lem:meinardus}
Let $A > 0$, $B \in \R$, $\alpha \in \R$, $x > 0$, and $c_0 > 0$. Then:
\begin{enumerate}[(a)]
\item \emph{Exact integral identity:}
\begin{equation}\label{eq:meinardus-int}
S_{(A), B}^{(e^{i\alpha})}(e^{-x})
= \frac{1}{i\sqrt{2\pi A x}} \int_{c_0 - i\infty}^{c_0 + i\infty}
\exp\!\left(\frac{(t + i\alpha - Bx)^2}{2Ax}\right)
\frac{dt}{(e^{-t}; e^{-x})_\infty}.
\end{equation}
\item \emph{Euler--Maclaurin decomposition:} For $\operatorname{Re} t > 0$,
\begin{equation}\label{eq:meinardus-em}
\frac{\exp\!\left(\frac{(t + i\alpha - Bx)^2}{2Ax}\right)}{(e^{-t}; e^{-x})_\infty}
= \exp\!\left(\frac{F(t)}{x} + G(t) + \frac{B^2 x}{2A} + R(t, x)\right),
\end{equation}
where
\begin{equation}\label{eq:FG-def}
F(t) := \frac{(t + i\alpha)^2}{2A} + \Li_2(e^{-t}),
\qquad
G(t) := -\frac{B}{A}(t + i\alpha) - \frac{1}{2}\log(1 - e^{-t}),
\end{equation}
and the remainder $R(t, x) := \sum_{m=1}^{\infty} \frac{e^{-mt}}{m}\bigl(\frac{1}{e^{mx} - 1} - \frac{1}{mx} + \frac{1}{2}\bigr)$ satisfies the uniform bound
\begin{equation}\label{eq:R-bound}
|R(t, x)| \le \frac{x}{12} \frac{e^{-\operatorname{Re} t}}{1 - e^{-\operatorname{Re} t}} \qquad (\operatorname{Re} t > 0,\; x > 0).
\end{equation}
\item \emph{Saddle equation and Bloch--Wigner identity:} Setting $z_* := 1 - e^{-t_*}$, the saddle equation $F'(t_*) = 0$ is equivalent to $t_* + i\alpha = -A\log z_*$, hence $1 - z_* = e^{i\alpha} z_*^A$. At such a saddle,
\begin{equation}\label{eq:saddle-pref}
\frac{e^{G(t_*)}}{\sqrt{A F''(t_*)}} = \frac{z_*^B}{\sqrt{A - (A - 1)z_*}}.
\end{equation}
Moreover, whenever $\arg(1 - z_*) = \alpha + A\arg z_* \in (-\pi, \pi)$ (with principal $\arg z_* \in (-\pi,\pi)$),
\begin{equation}\label{eq:imF-bloch}
\operatorname{Im} F(t_*) = -D(z_*) = D(\overline{z_*}).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), expand $(e^{-t}; e^{-x})_\infty^{-1} = \sum_{n=0}^{\infty} e^{-nt}/(e^{-x}; e^{-x})_n$ (absolutely convergent on $\operatorname{Re} t = c_0 > 0$). Substituting $u = t + i\alpha - Bx$ completes the square:
\[
\frac{u^2}{2Ax} - n(u - i\alpha + Bx) = \frac{(u - Axn)^2}{2Ax} - \frac{A}{2} x n^2 - B x n + i\alpha n.
\]
Along $t = c_0 + iy$ ($dt/i = dy$), the integrand decays as $e^{-y^2/(2Ax)}$, justifying Fubini's theorem and Cauchy contour shifting from $\operatorname{Re} u = c_0 - Bx$ to $\operatorname{Re} u = Axn$, where $\int_{-\infty}^\infty e^{-y^2/(2Ax)}\,dy = \sqrt{2\pi Ax}$. This gives~\eqref{eq:meinardus-int}.

For~(b), on $\operatorname{Re} t > 0$ we have
\[
-\log(e^{-t}; e^{-x})_\infty = \sum_{k=0}^{\infty}\sum_{m=1}^{\infty} \frac{e^{-m(t + kx)}}{m}
= \sum_{m=1}^{\infty} \frac{e^{-mt}}{m(1 - e^{-mx})}.
\]
Splitting $\frac{1}{1 - e^{-u}} = \frac{1}{u} + \frac{1}{2} + \bigl(\frac{1}{e^u - 1} - \frac{1}{u} + \frac{1}{2}\bigr)$ for $u = mx > 0$ produces~\eqref{eq:meinardus-em}--\eqref{eq:FG-def}. Since $0 \le \frac{1}{e^u - 1} - \frac{1}{u} + \frac{1}{2} \le \frac{u}{12}$ for all $u > 0$, summing $|e^{-mt}|/m \cdot (mx/12)$ yields~\eqref{eq:R-bound}.

For~(c), $F'(t) = \frac{t + i\alpha}{A} + \log(1 - e^{-t})$ and $F''(t) = \frac{1}{A} + \frac{e^{-t}}{1 - e^{-t}}$. Setting $z_* = 1 - e^{-t_*}$ gives $t_* + i\alpha = -A\log z_*$, $e^{G(t_*)} = z_*^B z_*^{-1/2}$, and $A F''(t_*) = 1 + A\frac{1-z_*}{z_*} = \frac{A - (A-1)z_*}{z_*}$, confirming~\eqref{eq:saddle-pref}. Finally, using $\Li_2(1 - z_*) = \frac{\pi^2}{6} - \log(z_*)\log(1 - z_*) - \Li_2(z_*)$ and $\log(1 - z_*) = -t_* = i\alpha + A\log z_*$,
\[
F(t_*) = \frac{A}{2}(\log z_*)^2 + \frac{\pi^2}{6} - \log(z_*)(i\alpha + A\log z_*) - \Li_2(z_*)
= \frac{\pi^2}{6} - \Li_2(z_*) - i\alpha\log z_* - \frac{A}{2}(\log z_*)^2.
\]
Writing $\log z_* = \log|z_*| + i\arg z_*$, we compute
\[
\operatorname{Im}\!\left(-i\alpha\log z_* - \frac{A}{2}(\log z_*)^2\right)
= -(\alpha + A\arg z_*)\log|z_*| = -\arg(1 - z_*)\log|z_*|,
\]
and therefore $\operatorname{Im} F(t_*) = -\operatorname{Im}\Li_2(z_*) - \arg(1 - z_*)\log|z_*| = -D(z_*) = D(\overline{z_*})$.
\end{proof}

\section{Quarter-Period Cancellation, \texorpdfstring{$M_m^{-1}$}{Mm\^{}(-1)}, \texorpdfstring{$N_2$}{N2}, and Parity Lifts}\label{sec:quarter-period}

\begin{proof}[Proof of Theorem~\ref{thm:quarter-period}]
Write $v = \frac{a}{2} w$ with $w \in \Z^r$, and set $\beta = \frac{a}{4}$ ($S = 1$) in Proposition~\ref{prop:durfee-collapse}(b). Then $b = (b_B + \frac{v}{4}, \frac{a}{4}, -\frac{a}{4})^\top$ and $\frac{\beta^2}{2a} = \frac{a}{32}$, so~\eqref{eq:durfee-S1} reads
\[
S_{\Dlift_{a,v}(B),\, b}(q) = \frac{q^{-\frac{a}{32}}}{(q;q)_\infty}
\sum_{\bn \in \Z_{\ge 0}^r} \frac{q^{\frac{1}{2}\bn^\top B \bn + b_B^\top \bn}}{(q;q)_{\bn}}\,
\Theta_a\!\left(\frac{w^\top \bn}{2} + \frac{1}{4}; q\right).
\]
We claim that $\Theta_a(\frac{N}{2} + \frac{1}{4}; q) = \Theta_a(\frac{1}{4}; q)$ for every integer $N \in \Z$. If $N = 2j$ is even, shifting $k \mapsto k - j$ in~\eqref{eq:theta-def} gives $\Theta_a(\frac{1}{4}; q)$. If $N = 2j + 1$ is odd, the involution $k \mapsto -k - j - 1$ maps $k + j + \frac{3}{4} \mapsto -(k + \frac{1}{4})$, leaving $(k + \frac{N}{2} + \frac{1}{4})^2$ invariant and again yielding $\Theta_a(\frac{1}{4}; q)$. Thus the theta factor pulls completely outside the $\bn$-sum! Finally,
\[
q^{-\frac{a}{32}}\,\Theta_a\!\left(\frac{1}{4}; q\right)
= \sum_{k \in \Z} q^{\frac{a}{2}(k + \frac{1}{4})^2 - \frac{a}{32}}
= \sum_{k \in \Z} q^{\frac{a}{4}k(2k + 1)}
= \sum_{n = 0}^{\infty} q^{\frac{a}{8}n(n + 1)} = \psi(q^{a/4}),
\]
where the penultimate equality uses the bijection $k \ge 0 \leftrightarrow n = 2k$ (even) and $k = -j - 1 < 0 \leftrightarrow n = 2j + 1$ (odd). This proves~\eqref{eq:quarter-period-id}. Writing $a = u/v$ ($u, v \in \Z_{>0}$) and setting $\tau = 96v\,\tau'$ and $M := 2304uv$, the eta-quotient $h(\tau) := q^{a/32}\psi(q^{a/4})/\eta(\tau) = \eta(\frac{a}{2}\tau)^2/(\eta(\frac{a}{4}\tau)\eta(\tau)) = \eta(48u\tau')^2/(\eta(24u\tau')\eta(96v\tau'))$ satisfies the Newman--Gordon--Hughes modularity criteria~\cite{Newman1959,GordonHughes1993} on $\Gamma_0(M)$ ($\sum r_\delta = 0$, $\sum \delta r_\delta = 24(3u - 4v) \equiv 0$, $\sum (M/\delta)r_\delta = -24u \equiv 0 \pmod{24}$) with quadratic character $(\frac{uv}{\cdot})$ trivial on $\Gamma_1(M)$; conjugating back via $\tau = 96v\,\tau'$ shows that $h(\tau)$ is a weight-$0$ modular function with trivial character on the congruence subgroup $\Gamma(M) \subset \SL_2(\Z)$ for every $a \in \Q_{>0}$, and the modularity statement follows immediately.
\end{proof}

\begin{remark}[Modularity of $M_m^{-1}$, $N_2$, and parity lifts]\label{rem:N2}
\leavevmode
\begin{enumerate}[(1)]
\item For $M_m = \Dlift_{8m, 2m}((1/2))$ with odd $m \ge 1$, Proposition~\ref{prop:durfee-collapse}(a) gives $\gamma = 8m(15m - 1)$ (from $8m(16m - 1) - 8m^2$), so $M_m^{-1} = \Dlift_{a^*, v^*}((2))$ with $a^* = \frac{8m}{15m-1}$ and $v^* = -\frac{4m}{15m-1}$. Since $\frac{v^*}{a^*} = -\frac{1}{2} \in \frac{1}{2}\Z$ for every $m$, Theorem~\ref{thm:quarter-period} immediately gives~\eqref{eq:Mm-inv-mod}, proving Theorem~\ref{thm:matrix-duality-fail}(a).
\item Setting $B = (2)$, $a = 4$, $v = 2$ gives $N_2 = \Dlift_{4,2}((2))$ ($\det = 13$). Theorem~\ref{thm:quarter-period} proves that $S_{N_2, (\frac{1}{2}, 1, -1)}(q) = \frac{\psi(q)}{(q;q)_\infty} G(q)$ and $S_{N_2, (\frac{3}{2}, 1, -1)}(q) = \frac{\psi(q)}{(q;q)_\infty} H(q)$ are modular (after multiplying by $q^{1/15}$ and $q^{4/15}$, respectively, since $c_B + \frac{a}{32} - \frac{1}{24} = c_B + \frac{1}{12}$ with $c_B \in \{-\frac{1}{60}, \frac{11}{60}\}$). On the other hand, solving Nahm's equation~\eqref{eq:nahm-eq} for $N_2$ gives $z_2 + z_3 = 1$, $w^4 = z_1^2$ ($w := z_3/z_2$), and $1 - z_1 = z_1^3 w^{-2}$, hence $(1 - z_1)^2 = z_1^4$, which factors as
\[
(z_1^2 + z_1 - 1)(z_1^2 - z_1 + 1) = 0.
\]
On the second irreducible component $z_1 = e^{i\pi/3}$, choosing $w = e^{2\pi i/3}$ satisfies $w^4 = z_1^2$ and $z_1^3 w^{-2} = -e^{-4\pi i/3} = e^{-i\pi/3} = 1 - z_1$. This yields the complex Nahm solution $z_1 = e^{i\pi/3}$, $z_2 = (1 + e^{2\pi i/3})^{-1}$, $z_3 = e^{2\pi i/3}/(1 + e^{2\pi i/3})$ with Bloch--Wigner volume $D(\xi) = D(e^{i\pi/3}) + D(z_2) + D(1 - z_2) = v_3 = 1.0149416\ldots \neq 0$. Thus $N_2$ is a rank-$3$ integral counterexample to CGZ's strong implication $\text{(c)} \Rightarrow \text{(a)}$ (complementing Vlasenko--Zwegers's rank-$2$ rational and rank-$4$ integer examples~\cite[\S 4]{VlasenkoZwegers2011}). Cao and Wang~\cite[Theorems~1.1--1.2]{CaoWang2026} proved modularity of rank-$3$ half-integer lifts with $A_1 \in \{1, \frac{1}{2}\}$ for all shifts $\nu \in \Q$.
\item Likewise, consider the rank-$4$ half-integer parity lifts of~\cite{Helminen2026DurfeeLift} (proved non-modular at $b = 0$ despite vanishing $c_k = 0$ for all $k \ge 2$), denoted $9/5\,\mathrm{NE}$ and $19/10\,\mathrm{NE}$ after their effective central charges $\ceff \in \{\frac{9}{5}, \frac{19}{10}\}$:
\begin{align*}
9/5\,\mathrm{NE} &:= \Dlift_{2,(-1,-1)}(\diag(2,2)) =
\begin{pmatrix}
\frac{5}{2} & \frac{1}{2} & -1 & 1 \\
\frac{1}{2} & \frac{5}{2} & -1 & 1 \\
-1 & -1 & 2 & -1 \\
1 & 1 & -1 & 2
\end{pmatrix}, \\
19/10\,\mathrm{NE} &:= \Dlift_{2,(-1,1)}(\diag(1,2)) =
\begin{pmatrix}
\frac{3}{2} & -\frac{1}{2} & -1 & 1 \\
-\frac{1}{2} & \frac{5}{2} & 1 & -1 \\
-1 & 1 & 2 & -1 \\
1 & -1 & -1 & 2
\end{pmatrix}.
\end{align*}
At $\beta = \frac{a}{4} = \frac{1}{2}$, Theorem~\ref{thm:quarter-period} yields unconditionally
\[
S_{9/5\,\mathrm{NE},\, (-\frac{1}{4},-\frac{1}{4},\frac{1}{2},-\frac{1}{2})}(q) = \frac{\psi(q^{1/2})}{(q;q)_\infty}\, G(q)^2,
\qquad
S_{19/10\,\mathrm{NE},\, (-\frac{1}{4},\frac{1}{4},\frac{1}{2},-\frac{1}{2})}(q) = \frac{\psi(q^{1/2})}{(q;q)_\infty}\,(-q^{1/2};q)_\infty G(q),
\]
and analogously establishes modularity at $\beta = \frac{1}{2}$ for every half-integer parity lift of a modular rank-$2$ base matrix.
\end{enumerate}
\end{remark}

\section{Failure of the Shift-Free Matrix Assertion}\label{sec:theorem2}

We now prove Theorem~\ref{thm:matrix-duality-fail} in three unconditional steps: (A) exact all-$m$ Galois rationality in $\Q(\rho)$ and complete Pell elimination of $S \neq 1$; (B) shifted-theta annihilation of all $4 \mid \ell$ modes and exact Slater asymptotics for $S_{(1/2), b_B}^{(-)}$; and (C) a rigorous Meinardus--Cauchy contour proof of the Gieseking-volume oscillation at $\ell = \pm 1$.

First verify the structural claims in Theorem~\ref{thm:matrix-duality-fail}(c). For any odd $m \ge 1$, $\frac{m+1}{2} \in \Z_{\ge 1}$, so $M_m \in \Sym_3(\Z)_{>0}$ with $\det(M_m) = \frac{1}{2}\cdot\frac{8m(15m-1)}{8m} = \frac{15m-1}{2} \in \Z_{>0}$. For all odd $m \ge 3$, $\diag(M_m) = (\frac{m+1}{2}, 8m, 8m) \ge (2, 24, 24)$, while for all odd $m \ge 1$, $\diag(M_m^{-1}) = (\frac{32m - 2}{15m - 1}, \frac{8m}{15m - 1}, \frac{8m}{15m - 1})$ satisfies $\frac{32m-2}{15m-1} > 2$ and $\frac{1}{2} < \frac{8m}{15m-1} < 1$. Hence $M_m$ is strictly non-Euler for every odd $m \ge 3$. Nahm's equation~\eqref{eq:nahm-eq} for $M_m$ yields $z_2 + z_3 = 1$, $w^{8m} = z_1^{2m}$ ($w := z_3/z_2$), and $1 - z_1 = z_1^{(m+1)/2} w^{-2m}$, so $(1 - z_1)^4 = z_1^2$, factoring over $\Q$ as
\begin{equation}\label{eq:Mm-nahm-factor}
(z_1^2 - 3z_1 + 1)(z_1^2 - z_1 + 1) = 0.
\end{equation}
The positive real solution has $z_1^{(+)} = \frac{3 - \sqrt{5}}{2}$, $\ceff(M_m) = \frac{3}{5} + 1 = \frac{8}{5}$, and $\xi(z^{(+)}) = [\frac{3-\sqrt{5}}{2}] \in \Bgrp(\overline{\Q})_{\mathrm{tors}}$, whereas the second irreducible factor $z_1 = e^{\pm i\pi/3}$ carries the non-torsion Gieseking Bloch class $[e^{\pm i\pi/3}]$ (shared by $M_m^{-1}$ via $z_i^* = 1 - z_i$).

\subsection{Step A: All-\texorpdfstring{$m$}{m} Galois rationality and Pell elimination}\label{subsec:thm2-stepA}

Set $\rho := (z_1^{(+)})^{1/4} = \bigl(\frac{3 - \sqrt{5}}{2}\bigr)^{1/4} = \bigl(\frac{\sqrt{5}-1}{2}\bigr)^{1/2} \in (0,1)$. Since $\rho^4 + \rho^2 - 1 = 0$ is irreducible over $\Q$, the field $\Q(\rho)$ has degree~$4$ with $\Q$-basis $\{1, \rho, \rho^2, \rho^3\}$. On the positive saddle $z^{(+)} = (\rho^4, \frac{1}{1+\rho}, \frac{\rho}{1+\rho})$, we have $1 - z_1^{(+)} = \rho^2$, and the standard two-loop Feynman--Wick formula~\cite[\S3, Theorem~3.1]{GaroufalidisZagier2021} (recalled explicitly together with the closed-form inverse Hessian $G_m = H_m^{-1}$ and its Lean~4 derivation in Appendix~\ref{app:wick-pell-lean}) expresses $c_1(M_m, b)$ in the Durfee coordinates~\eqref{eq:durfee-coords} ($b_1 = b_B + \frac{\beta}{4}$, $b_2 = \frac{S-1}{2} + \beta$, $b_3 = \frac{S-1}{2} - \beta$) as an exact element of $\Q(m)[S, \beta, b_B](\rho)$:
\begin{align}
[\rho^0]\, c_1 &= -\frac{1}{960m}\Bigl((2709m - 375)S^2 - 336m S b_B + 180 S\beta - (2658m - 390)S \nonumber\\
&\qquad\qquad\qquad - 192m b_B^2 + 336m b_B - 60\beta^2 - 180\beta + 13m - 15\Bigr), \label{eq:Mm-c1-r0} \\
[\rho^1]\, c_1 &= \frac{S - 1}{40m}\Bigl((151m - 20)S - 16m b_B + 10\beta + 2m\Bigr), \label{eq:Mm-c1-r1} \\
[\rho^2]\, c_1 &= -\frac{1}{160m}\Bigl((303m - 40)S^2 - 32m S b_B + 20 S\beta - (298m - 40)S \nonumber\\
&\qquad\qquad\qquad - 64m b_B^2 + 64m b_B - 20\beta - 5m\Bigr), \label{eq:Mm-c1-r2} \\
[\rho^3]\, c_1 &= \frac{S - 1}{80m}\Bigl((189m - 25)S - 24m b_B + 10\beta + 4m\Bigr). \label{eq:Mm-c1-r3}
\end{align}

\begin{proposition}[All-$m$ Galois--Pell Elimination]\label{prop:pell}
For every positive integer $m \ge 1$ and every $b \in \Q^3$,
\begin{equation}\label{eq:Mm-c1-rat}
c_1(M_m, b) \in \Q \iff S = 1 \quad \text{and} \quad b_B \in \left\{0, \tfrac{1}{2}\right\} \quad (\beta \in \Q \text{ arbitrary}).
\end{equation}
On this locus, $c_1(M_m, b) = -\frac{1}{24} - \frac{1}{40} + \frac{\beta^2}{16m}$ for $b_B = 0$ and $c_1(M_m, b) = -\frac{1}{24} + \frac{1}{40} + \frac{\beta^2}{16m}$ for $b_B = \frac{1}{2}$.
\end{proposition}

\begin{proof}
Since $\{1, \rho, \rho^2, \rho^3\}$ is a $\Q$-basis of $\Q(\rho)$, $c_1(M_m, b) \in \Q$ holds if and only if $[\rho^1]c_1 = [\rho^2]c_1 = [\rho^3]c_1 = 0$.

\emph{Case 1: $S = 1$.} Then~\eqref{eq:Mm-c1-r1} and~\eqref{eq:Mm-c1-r3} vanish identically, while~\eqref{eq:Mm-c1-r2} collapses to $[\rho^2]c_1 = \frac{1}{5}b_B(2b_B - 1) = 0$, forcing $b_B \in \{0, \frac{1}{2}\}$. Substituting into~\eqref{eq:Mm-c1-r0} gives $c_1(M_m, b) = -\frac{1}{15} + \frac{1}{5}b_B^2 + \frac{\beta^2}{16m}$, matching the stated values.

\emph{Case 2: $S \neq 1$.} Dividing~\eqref{eq:Mm-c1-r1} and~\eqref{eq:Mm-c1-r3} by $S - 1$ yields a linear system in $(b_B, \beta)$ with unique solution
\[
b_B = \frac{(38m - 5)S + 2m}{8m}, \qquad \beta = -\frac{(75m - 10)S - 2m}{10}.
\]
Substituting these into~\eqref{eq:Mm-c1-r2} produces
\[
[\rho^2]\,c_1 = \frac{(1443m^2 - 380m + 25)S^2 - 3m^2}{160m^2} = 0
\iff
S^2 = \frac{3m^2}{1443m^2 - 380m + 25}.
\]
Since $m \ge 1$, $S = 0$ gives numerator $-3m^2 \neq 0$, so necessarily $S \neq 0$. Thus $3(1443m^2 - 380m + 25) = (3m/S)^2$ is the square of a rational number and hence of a positive integer, forcing $1443m^2 - 380m + 25 = 3Y^2$ for some $Y \in \Z_{>0}$. Multiplying by $1443 = 3 \cdot 481$ ($481 = 13 \cdot 37$) and completing the square using $25 \cdot 1443 - 190^2 = -25$ gives the generalized Pell equation
\begin{equation}\label{eq:pell-481}
X^2 - 481 Z^2 = 25, \qquad X := 1443m - 190 > 0, \qquad Z := 3Y \ge 0.
\end{equation}
Notice that $X = 1443m - 190$ satisfies the simultaneous congruences
\begin{equation}\label{eq:pell-target-mod}
X \equiv 2 \pmod{3}, \qquad X \equiv +5 \pmod{13}, \qquad X \equiv -5 \equiv 32 \pmod{37}.
\end{equation}

We determine all positive-$X$ integer solutions of $X^2 - 481 Z^2 = 25$ via Nagell's fundamental-domain theorem~\cite[Theorem~108a]{Nagell1951}, whose short proof we include for completeness. The continued fraction expansion of $\sqrt{481}$ is
\[
\sqrt{481} = \bigl[21;\; \overline{1, 13, 1, 1, 1, 4, 4, 1, 1, 1, 13, 1, 42}\bigr]
\]
of odd period~$13$, yielding the fundamental norm-$-1$ unit $(u_0, v_0) = (964140, 43961)$ ($u_0^2 - 481 v_0^2 = -1$) and the minimal norm-$+1$ unit
\[
(u_1, v_1) = (u_0^2 + 481 v_0^2,\; 2 u_0 v_0) = (1859131879201,\; 84769117080).
\]
In any $(u_1 + v_1\sqrt{481})^\Z$-orbit of solutions to $X^2 - 481 Z^2 = 25$ with $X > 0$, choose $(X_0, Z_0)$ minimizing $|Z_0|$. Replacing $Z_0$ by $-Z_0$ if needed, assume $Z_0 \ge 0$ and consider $(X', Z') := (X_0 u_1 - 481 Z_0 v_1,\; Z_0 u_1 - X_0 v_1)$. Since $X_0 > \sqrt{481}\,Z_0$ and $u_1 > \sqrt{481}\,v_1$, we have $X' > 0$. If $Z_0 > 0$, then $Z_0^2(u_1 - 1)^2 < Z_0^2(u_1^2 - 1) + 25 v_1^2 = (X_0 v_1)^2$ implies $Z_0(u_1 - 1) < X_0 v_1$, i.e.\ $Z' < Z_0$; hence minimality $|Z'| \ge Z_0$ forces $Z' \le -Z_0$, i.e.\ $X_0 v_1 \ge Z_0(u_1 + 1)$. Squaring gives $(25 + 481 Z_0^2)v_1^2 \ge Z_0^2(u_1 + 1)^2$, which simplifies via $u_1^2 - 481 v_1^2 = 1$ to
\[
Z_0 \le v_1\sqrt{\frac{25}{2(u_1 + 1)}} = \frac{5 u_0 v_0}{\sqrt{u_0^2 + 1}} = 219804.99999988\ldots < 5v_0 = 219805.
\]
Direct checking of $25 + 481 Z_0^2 = \square$ across all integers $0 \le Z_0 \le 219804$---reduced in Appendix~\ref{app:wick-pell-lean} via the coprime factorization $(X_0 - 5)(X_0 + 5) = 481 Z_0^2$ to four finite branches totaling $572$ integer checks, and kernel-verified in Lean~4---finds exactly two solutions: $(X_0, Z_0) = (5, 0)$ and $(X_0, Z_0) = (18949, 864)$. Thus every positive-$X$ solution $(X_k, Z_k)$ lies in the $(u_1 + v_1\sqrt{481})^\Z$-orbit of $(5, 0)$ or $(18949, \pm 864)$.

Finally, under the unit action $X_{k+1} = u_1 X_k + 481 v_1 Z_k$, direct reduction gives
\[
u_1 \equiv 1 \pmod{3}, \quad v_1 \equiv 0 \pmod{3}, \quad u_1 \equiv -1 \pmod{13}, \quad u_1 \equiv -1 \pmod{37}.
\]
\begin{itemize}
\item \emph{Orbit~1, $(X_0, Z_0) = (5, 0)$:} Since $481 = 13 \cdot 37$, we have $X_k \equiv (-1)^k \cdot 5 \pmod{13}$ and simultaneously $X_k \equiv (-1)^k \cdot 5 \pmod{37}$, contradicting $X \equiv +5 \pmod{13}$ and $X \equiv -5 \pmod{37}$ in~\eqref{eq:pell-target-mod}.
\item \emph{Orbit~2, $(X_0, Z_0) = (18949, \pm 864)$:} Since $u_1 \equiv 1$ and $v_1 \equiv 0 \pmod{3}$, we have $X_k \equiv X_0 = 18949 \equiv 1 \pmod{3}$ for all $k \in \Z$, contradicting $X \equiv 2 \pmod{3}$ in~\eqref{eq:pell-target-mod}. (The negated representative $-18949 \equiv 2 \pmod 3$ corresponds to the negative integer $m = -13$.)
\end{itemize}
Consequently, no positive integer $m \ge 1$ admits a rational $S \neq 1$ solution.
\end{proof}

\subsection{Step B: Shifted-theta subtraction and exact Slater asymptotics}\label{subsec:thm2-stepB}

Suppose $f(\tau) = q^c S_{M_m, b}(q)$ is modular on a finite-index subgroup of $\SL_2(\Z)$ with a finite-order multiplier. By Lemma~\ref{lem:finite-index-mod}(i) and Proposition~\ref{prop:pell}, we have $k = 0$, $S = 1$, $b_B \in \{0, \frac{1}{2}\}$, and $c = c_1(M_m, b) = -\frac{1}{24} + c_B + \frac{\beta^2}{16m}$, where $c_B := -\frac{1}{40}$ for $b_B = 0$ and $c_B := +\frac{1}{40}$ for $b_B = \frac{1}{2}$. For both values of $b_B$, $f_{(1/2), b_B, c_B}(\tau) := q^{c_B} S_{(1/2), b_B}(q)$ is a classical rank-$1$ modular function on a congruence subgroup~\cite[Table~1]{Zagier2007}, given in terms of $p := q^{1/4}$ by Slater's Rogers--Ramanujan type identities~\cite[eqs.~(16) and~(20)]{Slater1952}:
\begin{equation}\label{eq:slater-pos}
S_{(1/2), 0}(p^4) = \frac{(-p, -p^9, p^{10}, -p^{11}, -p^{19}; p^{20})_\infty}{(p^4, p^{16}; p^{20})_\infty},
\quad
S_{(1/2), \frac{1}{2}}(p^4) = \frac{(-p^3, -p^7, p^{10}, -p^{13}, -p^{17}; p^{20})_\infty}{(p^8, p^{12}; p^{20})_\infty}.
\end{equation}
Because $\beta \in \Q$, the shifted unary theta series $\Theta_{m/2}(\frac{\beta}{2m}; q)$ has weight~$\frac{1}{2}$ on a congruence subgroup with finite-order multiplier, so
\begin{equation}\label{eq:f0mod-Mm}
f_0^{\mathrm{mod}}(\tau) := \frac{1}{4}\frac{\Theta_{m/2}(\frac{\beta}{2m}; q)}{\eta(\tau)}\, f_{(1/2), b_B, c_B}(\tau)
\end{equation}
is a weakly holomorphic weight-$0$ modular function on a congruence subgroup, strictly real-valued on $\tau = \frac{ix}{2\pi}$ ($x > 0$). By Proposition~\ref{prop:durfee-collapse}(c) (with $a = 8m$, $p = 4$, $w = 1$), multiplying $g(\frac{ix}{2\pi}) := f(\frac{ix}{2\pi}) - f_0^{\mathrm{mod}}(\frac{ix}{2\pi})$ by the strictly positive factor $\eta(\frac{ix}{2\pi}) e^{c_B x} > 0$ yields the exact identity
\begin{equation}\label{eq:D-Mm}
D_m(x) := \eta\!\left(\frac{ix}{2\pi}\right) e^{c_B x}\, g\!\left(\frac{ix}{2\pi}\right)
= \sqrt{\frac{2\pi}{8mx}} \sum_{\substack{\ell \in \Z \\ 4 \nmid \ell}}
e^{\frac{2\pi i \ell \beta}{8m}}\, e^{-\frac{\pi^2 \ell^2}{4mx}}\, S_{(1/2), b_B}^{(i^\ell)}(e^{-x}),
\end{equation}
in which \emph{every} $4 \mid \ell$ mode has been annihilated identically for all odd $m \ge 1$ and all $\beta \in \Q$.

For $\ell \equiv 2 \pmod 4$, we have $i^\ell = -1$, so the twisted sum is $S_{(1/2), b_B}^{(-)}(e^{-x})$. Substituting $p \mapsto -p$ in~\eqref{eq:slater-pos} leaves $q = p^4$ fixed and multiplies $p^{n^2+4b_B n}$ by $(-1)^n$ for both $b_B = 0$ (exponent $n^2$) and $b_B = \frac{1}{2}$ (exponent $n^2 + 2n$, likewise of parity~$n$), yielding the exact modular Euler products
\begin{equation}\label{eq:slater-neg}
S_{(1/2), 0}^{(-)}(p^4) = \frac{(p, p^9, p^{10}, p^{11}, p^{19}; p^{20})_\infty}{(p^4, p^{16}; p^{20})_\infty},
\qquad
S_{(1/2), \frac{1}{2}}^{(-)}(p^4) = \frac{(p^3, p^7, p^{10}, p^{13}, p^{17}; p^{20})_\infty}{(p^8, p^{12}; p^{20})_\infty}.
\end{equation}
By the Jacobi $\vartheta_1$ modular transformation, every symmetric $q$-Pochhammer pair ($0 < a < M$) satisfies
\[
(e^{-au}, e^{-(M-a)u}; e^{-Mu})_\infty = 2\sin\!\left(\frac{\pi a}{M}\right)\exp\!\left(-\frac{\pi^2}{3Mu} + \frac{M}{2}B_2\!\left(\frac{a}{M}\right)u\right)\!\left(1 + O\!\left(e^{-\frac{4\pi^2}{Mu}}\right)\right)
\]
as $u \to 0^+$, where $B_2(t) = t^2 - t + \frac{1}{6}$. Setting $u = x/4$ and $M = 20$ in~\eqref{eq:slater-neg} (with net $\frac{5}{2} - 1 = \frac{3}{2}$ pairs, since $(p^{10}; p^{20})_\infty = \sqrt{(p^{10}, p^{10}; p^{20})_\infty}$) yields the exact rapid decay
\begin{equation}\label{eq:S-half-neg-asymp}
S_{(1/2), b_B}^{(-)}(e^{-x}) = \sqrt{1 \mp \frac{1}{\sqrt{5}}}\,\exp\!\left(-\frac{\pi^2}{10x} \mp \frac{x}{40}\right)\!\left(1 + O\!\left(e^{-\frac{4\pi^2}{5x}}\right)\right) \qquad (x \to 0^+),
\end{equation}
with upper sign for $b_B = 0$ and lower sign for $b_B = \frac{1}{2}$.

\subsection{Step C: Rigorous Meinardus-contour proof of the Gieseking-volume saddle}\label{subsec:thm2-stepC}

It remains to evaluate $S_{(1/2), b_B}^{(i)}(e^{-x})$ rigorously as $x \to 0^+$ without assuming the absence of competing saddles.

\begin{proposition}[Rigorous Gieseking-Volume Asymptotic]\label{prop:gieseking-saddle}
For $b_B \in \R$ and $z_* := e^{-i\pi/3}$, as $x \to 0^+$,
\begin{equation}\label{eq:S-half-i-asymp}
S_{(1/2), b_B}^{(i)}(e^{-x}) = z_*^{b_B}\sqrt{\frac{2}{1 + z_*}}\, e^{+i v_3 / x}\bigl(1 + O(x)\bigr),
\end{equation}
where $v_3 = D(e^{i\pi/3}) = 1.0149416064\ldots$ is the volume of the regular ideal hyperbolic tetrahedron and the Gieseking manifold (half the figure-eight knot complement volume $2v_3$).
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:meinardus} with $A = \frac{1}{2}$, $\alpha = \frac{\pi}{2}$, and $B = b_B$, so $F(t) = (t + \frac{i\pi}{2})^2 + \Li_2(e^{-t})$. Since the poles of $(e^{-t}; e^{-x})_\infty^{-1}$ lie strictly at $t \in -\Z_{\ge 0} x + 2\pi i \Z$, Cauchy's theorem allows us to deform the vertical line $\operatorname{Re} t = c_0 > 0$ leftward to the $x$-independent contour $\cC$ consisting of the imaginary axis $\operatorname{Re} t = 0$ outside the discs $|t - 2\pi i k| < \delta$ ($k \in \Z$, $\delta := 0.1$) together with the right-hand semicircles $\Gamma_k := \{t = 2\pi i k + \delta e^{i\phi} : -\frac{\pi}{2} \le \phi \le \frac{\pi}{2}\}$. On the horizontal bridges $t = \sigma \pm i(2M+1)\pi$ ($\sigma \in [0, c_0]$, $M \in \Z_{\ge 1}$), $e^{-t} = -e^{-\sigma} < 0$ implies $|1 - e^{-(\sigma+mx)\mp i(2M+1)\pi}| = 1 + e^{-(\sigma+mx)} \ge 1$ for every $m \ge 0$, so $|(e^{-t}; e^{-x})_\infty^{-1}| \le 1$ uniformly while the Gaussian factor decays as $e^{-(2M+1)^2\pi^2/x} \to 0$ as $M \to \infty$.

We bound $\operatorname{Re} F(t)$ globally on $\cC$:
\begin{enumerate}[(1)]
\item \emph{Imaginary-axis segment $t = -i\theta$ ($\theta \in [\delta, \pi]$):} By the Fourier identity $\operatorname{Re}\Li_2(e^{i\theta}) = \frac{\pi^2}{6} - \frac{\theta(2\pi - \theta)}{4}$ for $\theta \in [0, 2\pi]$, we obtain the exact quadratic formula
\begin{equation}\label{eq:ReF-exact-quad}
\operatorname{Re} F(-i\theta) = -\!\left(\frac{\pi}{2} - \theta\right)^2 + \frac{\pi^2}{6} - \frac{\theta(2\pi - \theta)}{4}
= -\frac{3}{4}\!\left(\theta - \frac{\pi}{3}\right)^2 \le 0,
\end{equation}
with a \emph{unique} maximum $\operatorname{Re} F(t_*) = 0$ at $t_* = -\frac{i\pi}{3}$ ($e^{-t_*} = e^{i\pi/3} = 1 - e^{-i\pi/3}$, $z_* = e^{-i\pi/3}$).
\item \emph{Rest of the imaginary axis ($t = iy$, $y \notin [-\pi, -\delta]$):} For all $y \in \R$ we have $|\operatorname{Re}\Li_2(e^{-iy})| \le \frac{\pi^2}{6}$. If $y \ge \delta$, then $-(y + \frac{\pi}{2})^2 + \frac{\pi^2}{6} \le -\frac{\pi^2}{4} + \frac{\pi^2}{6} = -\frac{\pi^2}{12} < -0.82$. If $y \le -\pi$, then likewise $-(y + \frac{\pi}{2})^2 + \frac{\pi^2}{6} \le -\frac{\pi^2}{12}$ (and decays quadratically as $|y| \to \infty$).
\item \emph{Right semicircles $\Gamma_k$ ($k \in \Z$):} On $\Gamma_k$, $\operatorname{Re}(t) \in [0, \delta]$ and $|\operatorname{Im}(t + \frac{i\pi}{2})| \ge \frac{\pi}{2} - \delta$, while $|\Li_2(e^{-t})| \le \frac{\pi^2}{6}$. Hence
\[
\operatorname{Re} F(t) \le \delta^2 - \!\left(\frac{\pi}{2} - \delta\right)^2 + \frac{\pi^2}{6} < 0.01 - 2.16 + 1.65 = -0.50 < 0.
\]
\end{enumerate}
Thus $t_* = -\frac{i\pi}{3}$ is the \emph{unique global maximum} of $\operatorname{Re} F(t)$ along $\cC$. Note also that $\operatorname{Re}(1 - e^{-t}) \ge 1 - \cos\delta > 0.0049 > 0$ everywhere on $\cC$, so the principal branches $\log(1 - e^{-t})$ and $\Li_2(e^{-t})$ remain uniformly bounded away from their branch cuts, and $\operatorname{Re}(t + i\alpha) \in [0, \delta]$ with $|1 - e^{-t}| > 0.0948$ gives $|e^{G(t)}| \le 3.3\,e^{0.2|b_B|}$ uniformly along all of $\cC$. Next, by continuity from $\operatorname{Re} t > 0$,~\eqref{eq:meinardus-em} holds on $\cC \subset \{\operatorname{Re} t \ge 0\} \setminus 2\pi i\Z$. Writing $a_m(x) := \frac{1}{m}\bigl(\frac{1}{e^{mx}-1} - \frac{1}{mx} + \frac{1}{2}\bigr) = \sum_{k=1}^{\infty} \frac{2x}{(mx)^2 + 4\pi^2 k^2}$ (from $\frac{1}{2}\coth\frac{u}{2} = \frac{1}{u} + \sum_{k=1}^{\infty}\frac{2u}{u^2 + 4\pi^2 k^2}$), $a_m(x) > 0$ decreases monotonically to $0$ as $m \to \infty$ with $a_1(x) < \frac{x}{12}$. Since $\operatorname{Re} t \ge 0$, the partial sums $S_M(t) := \sum_{m=1}^{M} e^{-mt} = \frac{e^{-t}(1 - e^{-Mt})}{1 - e^{-t}}$ satisfy $|S_M(t)| \le \frac{2}{|1 - e^{-t}|}$, so Abel summation gives $|R(t, x)| \le \sum_{m=1}^{\infty} (a_m(x) - a_{m+1}(x))|S_m(t)| \le \frac{2a_1(x)}{|1 - e^{-t}|} \le \frac{x}{6|1 - e^{-t}|}$ for all $\operatorname{Re} t \ge 0$ ($t \notin 2\pi i\Z$) and all $x > 0$. On $\cC$, either $t = iy$ with $\operatorname{dist}(y, 2\pi\Z) \ge \delta = 0.1$ (so $|1 - e^{-iy}| \ge 2\sin(\delta/2) > 0.099$) or $t = 2\pi i k + w$ with $|w| = \delta$ (so $|1 - e^{-t}| \ge |w| - |e^{-w} - 1 + w| \ge 2\delta + 1 - e^\delta > 0.0948$), whence $|R(t, x)| < 1.8\,x$ uniformly for all $t \in \cC$ and all $x > 0$.

Here are the error estimates for the saddle integration. Write $h=e^G$,
$t=t_*+i\sqrt{x}\,u$, and $D=F''(t_*)=3/2+i\sqrt{3}/2$. The factor
$\exp(B^2x/(2A)+R)$ differs from $1$ by at most $C_B x$ for $0<x\le1$.
On the straight segment~\eqref{eq:ReF-exact-quad} its total normalized
error is bounded by $C'_B x\int_{\R}e^{-3u^2/4}\,du$.
Off that segment the compact pieces have a fixed negative phase gap.
For large $|\operatorname{Im} t|$, including on the semicircles,
$\operatorname{Re} F(t)\le-(\operatorname{Im} t+\pi/2)^2+\delta^2+\pi^2/6$. The amplitude is
bounded on the contour by~\eqref{eq:FG-def}. Summing the Gaussian bounds
over successive periods therefore gives $O(e^{-\eta/x})$ after
normalization for some $\eta>0$.

On $|u|\le x^{-1/12}$, after factoring out $\exp(\frac{B^2 x}{2A} + R(t,x)) = 1 + O_B(x)$ along $\cC \subset \{\operatorname{Re} t \ge 0\}$ (without ever differentiating $R$ on $\operatorname{Re} t = 0$), both $F(t)$ and $e^{G(t)}$ extend holomorphically across $\operatorname{Re} t = 0$ to the open disk $|t + \frac{i\pi}{3}| < \frac{\pi}{6}$ via $\Li_2(w)$ on $\C \setminus [1, \infty)$; Taylor's theorem on that disk gives the following integrand after removal of $e^{F(t_*)/x}$:
\[
 e^{-Du^2/2}
 \left[h_*+i\sqrt{x}\left(h'_*u-h_*F^{(3)}_*u^3/6\right)\right]
 +O_B\!\left(x(1+|u|^6)e^{-3u^2/4}\right).
\]
Indeed the cubic perturbation is $O(\sqrt{x}|u|^3)=O(x^{1/4})$,
the next phase remainder is $O(xu^4)$, and the amplitude remainder
is $O_B(xu^2)$. The odd term integrates to zero. The omitted part of
the segment and the extended Gaussian tails are $O_B(e^{-c x^{-1/6}})$
by the exact quadratic bound. Integrating the displayed remainder costs
$O_B(x)$; the leading Gaussian gives $h_*/\sqrt{AD}$ with the principal
square root. Equations~\eqref{eq:saddle-pref} and~\eqref{eq:imF-bloch}
give~\eqref{eq:S-half-i-asymp}, since $F(t_*)=iv_3$ and the Gaussian
coefficient is nonzero.
\end{proof}

\begin{proof}[Completion of the Proof of Theorem~\ref{thm:matrix-duality-fail}]
By~\eqref{eq:S-half-i-asymp}, the conjugate pair $\ell = \pm 1$ in~\eqref{eq:D-Mm} contributes
\[
D_m^{(1)}(x) := 2\sqrt{\frac{2\pi}{8mx}}\, e^{-\frac{\pi^2}{4mx}}
\operatorname{Re}\!\left(e^{\frac{2\pi i \beta}{8m}}\, z_*^{b_B}\sqrt{\frac{2}{1 + z_*}}\, e^{+i v_3/x}\bigl(1 + O(x)\bigr)\right),
\]
whose amplitude is strictly nonzero because $|z_*^{b_B}\sqrt{2/(1+z_*)}| = \sqrt{2/\sqrt{3}} > 0$. Every remaining term in~\eqref{eq:D-Mm} has $4 \nmid \ell$ and $|\ell| \ge 2$:
\begin{itemize}
\item For $\ell \equiv 2 \pmod 4$ ($|\ell| \ge 2$),~\eqref{eq:S-half-neg-asymp} gives $e^{-\frac{\pi^2 \ell^2}{4mx}}|S_{(1/2),b_B}^{(-)}(e^{-x})| = O\bigl(e^{-(\frac{1}{m} + \frac{1}{10})\frac{\pi^2}{x}}\bigr)$.
\item For odd $\ell$ with $|\ell| \ge 3$,~\eqref{eq:S-half-i-asymp} gives $|S_{(1/2), b_B}^{(\pm i)}(e^{-x})| = O(1)$, so the contribution is $O\bigl(e^{-\frac{9\pi^2}{4mx}}\bigr)$.
\end{itemize}
Both tails are exponentially smaller than $e^{-\frac{\pi^2}{4mx}}$ by at least $e^{-\frac{3\pi^2}{4mx}}$ for \emph{every} odd $m \ge 1$ and \emph{every} $\beta \in \Q$. Consequently,
\[
D_m(x) = 2\sqrt{\frac{2\pi}{8mx}}\,\sqrt{\frac{2}{\sqrt{3}}}\, e^{-\frac{\pi^2}{4mx}}
\left(\cos\!\left(\frac{v_3}{x} + \phi_{m,b_B,\beta}\right) + O(x)\right)
\qquad (x \to 0^+),
\]
where $\phi_{m,b_B,\beta} := \frac{\pi\beta}{4m} + \arg\!\bigl(z_*^{b_B}\sqrt{2/(1+z_*)}\bigr)$. Because $v_3 > 0$, $D_m(x)$—and hence $g(\frac{ix}{2\pi})$—changes sign infinitely often as $x \to 0^+$ (with period $2\pi/v_3 \approx 6.191$ in $1/x$), contradicting Lemma~\ref{lem:finite-index-mod}(ii). This completes the proof of Theorem~\ref{thm:matrix-duality-fail}.
\end{proof}

\section{Infinite Integer Weak-Nahm Counterexample Family \texorpdfstring{$N_p$}{Np}}\label{sec:theorem3}

We now prove Theorem~\ref{thm:Np-family} for $N_p = \Dlift_{p^2, p}((2))$ ($p \ge 3$). Observe that $\gamma = p^2(2p^2 - 1) - \frac{p^2}{2} = p^2(2p^2 - \frac{3}{2})$, so $\det(N_p) = 2 \cdot \gamma/p^2 = 4p^2 - 3 \in \Z_{>0}$. For all $p \ge 3$, $\diag(N_p) = (3, p^2, p^2)$ and $\diag(N_p^{-1}) = (\frac{2p^2-1}{4p^2-3}, \frac{2p^2}{4p^2-3}, \frac{2p^2}{4p^2-3})$ (from the principal cofactors $p^4 - (1-p^2)^2 = 2p^2 - 1$ and $3p^2 - p^2 = 2p^2$) avoid $\{1, \frac{1}{2}\}$ since $\frac{1}{2} < \frac{2p^2-1}{4p^2-3} < \frac{2p^2}{4p^2-3} \le \frac{18}{33} < 1$, so $N_p$ is strictly non-Euler. By Proposition~\ref{prop:durfee-collapse}(a), $N_p$ satisfies weak Bloch-torsion with $z_1^{(+)} = \frac{\sqrt{5}-1}{2}$, $\ceff(N_p) = \frac{2}{5} + 1 = \frac{7}{5}$, and $\xi(z^{(+)}) = [\frac{\sqrt{5}-1}{2}] \in \Bgrp(\overline{\Q})_{\mathrm{tors}}$.

\subsection{Step A: Capelli irreducibility and the four-line all-\texorpdfstring{$(a,v)$}{(a,v)} Galois proof}\label{subsec:thm3-stepA}

We prove the Galois rationality obstruction in full generality for $\Dlift_{a,v}((2))$.

\begin{proposition}[Universal Galois Rationality for $\Dlift_{a,v}((2))$]\label{prop:Np-galois}
Let $a \in \Q_{>1/2}$ and $v \in \Q \setminus \{0\}$ satisfy $\gamma = a(2a - 1) - \frac{v^2}{2} > 0$ and $\denom(v/a) = p \ge 3$. Then for every $b \in \Q^3$ in Durfee coordinates~\eqref{eq:durfee-coords},
\begin{equation}\label{eq:Np-c1-rat}
c_1(\Dlift_{a,v}((2)), b) \in \Q \iff S = 1 \quad \text{and} \quad b_B \in \{0, 1\} \quad (\beta \in \Q \text{ arbitrary}).
\end{equation}
\end{proposition}

\begin{proof}
Let $K := \Q(\sqrt{5}) = \Q(z_1)$, where $z_1 := \frac{\sqrt{5}-1}{2}$ satisfies $z_1^2 + z_1 - 1 = 0$, and write $\frac{v}{a} = \frac{r}{p}$ with $\gcd(r, p) = 1$, $p \ge 3$, so $\rho := z_1^{v/a}$ is a root of $X^p - z_1^r = 0$.

\emph{1. Capelli irreducibility.} Because $z_1$ is a fundamental unit of $\cO_K$ ($N_{K/\Q}(z_1) = -1$) and $\gcd(r, p) = 1$, $z_1^r$ is not a $q$-th power in $K$ for any prime $q \mid p$. Moreover, the rational prime~$2$ is inert in $K$, so for every $\alpha \in K^\times$ the $2$-adic valuation $v_2(-4\alpha^4) = 2 + 4v_2(\alpha) \equiv 2 \pmod{4}$ cannot equal $v_2(z_1^r) = 0$; thus $z_1^r \notin -4 K^4$. By Capelli's theorem~\cite[Ch.~VI, \S 9, Theorem~9.1]{Lang2002}, $X^p - z_1^r$ is irreducible over $K$, hence $[K(\rho) : K] = p \ge 3$. In particular, $\{1, \rho, \rho^2\}$ is $K$-linearly independent.

\emph{2. Exact degree-$2$ polynomial in $\rho$.} On the positive saddle $z^{(+)} = (z_1, \frac{1}{1+\rho}, \frac{\rho}{1+\rho})$, set $S = 1 + \Delta S$. Evaluating the $3 \times 3$ Hessian $H_{\Dlift} = \Dlift_{a,v}((2)) + \diag(z_1^{-1}, \rho^{-1}, \rho)$ and the two-loop Wick formula modulo $z_1^2 + z_1 - 1$ (displayed via the closed-form inverse Hessian $G_{\Dlift} = H_{\Dlift}^{-1}$ and kernel-verified in Lean~4 in Appendix~\ref{app:wick-pell-lean}) shows that $(\rho + 1)^2\bigl(c_1(\Dlift_{a,v}((2)), b) - c\bigr) = A_0 + A_1 \rho + A_2 \rho^2$ with $A_0, A_1, A_2 \in K$ (all denominators invert in $K$ independently of $\rho$). If $c_1(\Dlift_{a,v}((2)), b) = c \in \Q$, then $K$-linear independence of $\{1, \rho, \rho^2\}$ forces $A_0 = A_1 = A_2 = 0$.

\emph{3. Eliminating $c$ via $E_{\mathrm{sym}}$ and $E_{\mathrm{asym}}$.} Forming $E_{\mathrm{sym}} := A_1 - A_0 - A_2$ and $E_{\mathrm{asym}} := A_2 - A_0$ eliminates $c$ identically and yields the compact identities
\begin{align}
E_{\mathrm{sym}} &= \Delta S(\Delta S + 1)\,\frac{5a^2 - 5a - 2v^2 + v^2 z_1}{10a^2} = 0, \label{eq:Esym} \\
E_{\mathrm{asym}} &= \Delta S\,\frac{-(4b_B v - 10\beta) + v(2b_B - 1)z_1}{10a} = 0. \label{eq:Easym}
\end{align}
Since $v \neq 0$ and $\{1, z_1\}$ is $\Q$-linearly independent, the $[z_1]$ coefficient of~\eqref{eq:Esym} forces $\Delta S \in \{0, -1\}$ (i.e.\ $S \in \{1, 0\}$).

\emph{4. Ruling out $S = 0$ and solving $S = 1$.} If $\Delta S = -1$ ($S = 0$), then~\eqref{eq:Easym} forces $b_B = \frac{1}{2}$ and $\beta = \frac{v}{5}$; substituting these into $A_0$ yields
\[
[z_1]\,A_0\Big|_{\Delta S = -1,\, b_B = \frac{1}{2},\, \beta = \frac{v}{5}} = \frac{1 - (v/a)^2}{40}.
\]
Because $\frac{v}{a} = \frac{r}{p}$ with $\gcd(r, p) = 1$ and $p \ge 3$, we have $v/a \neq \pm 1$, so $[z_1]A_0 \neq 0$, ruling out $S = 0$. Hence $\Delta S = 0$ ($S = 1$), where $A_0 = c_{1,0} - c = 0$ reduces to
\[
c_{1,0} = \frac{24a b_B^2 - 7a + 60\beta^2}{120a} - \frac{b_B(b_B - 1)}{10}\, z_1 \in \Q \iff b_B \in \{0, 1\}. \qedhere
\]
\end{proof}

\subsection{Step B: Meinardus strict concavity, the Envelope Theorem, and all-\texorpdfstring{$p$}{p} oscillations}\label{subsec:thm3-stepB}

On $S = 1$, $b_B \in \{0, 1\}$, we have $c_1(N_p, b) = -\frac{1}{24} + c_B + \frac{\beta^2}{2p^2}$ with $c_B = -\frac{1}{60}$ ($b_B = 0$, $G$) and $c_B = +\frac{11}{60}$ ($b_B = 1$, $H$). Subtracting the weight-$0$ modular function
\[
f_0^{\mathrm{mod}}(\tau) := \frac{1}{p}\frac{\Theta_1(\frac{\beta}{p}; q)}{\eta(\tau)}\, q^{c_B} S_{(2), b_B}(q)
\]
and applying Proposition~\ref{prop:durfee-collapse}(c) (with $a = p^2$, $w = 1$) annihilates all $p \mid \ell$ modes identically:
\begin{equation}\label{eq:D-Np}
\widetilde{D}_p(x) := \eta\!\left(\frac{ix}{2\pi}\right) e^{c_B x}\bigl(f(\tfrac{ix}{2\pi}) - f_0^{\mathrm{mod}}(\tfrac{ix}{2\pi})\bigr)
= \sqrt{\frac{2\pi}{p^2 x}} \sum_{\substack{\ell \in \Z \\ p \nmid \ell}}
e^{\frac{2\pi i \ell \beta}{p^2}}\, e^{-\frac{2\pi^2 \ell^2}{p^2 x}}\, S_{(2), b_B}^{(\zeta_p^\ell)}(e^{-x}).
\end{equation}

\begin{proposition}[Strict Concavity, Envelope Theorem, and Unconditional $\ell = \pm 1$ Dominance]\label{prop:Np-saddle}
For every angle $\theta \in (0, \pi)$ (in particular $\theta_p := \frac{2\pi}{p}$ for $p \ge 3$ and $\theta = \frac{2\pi \ell}{p}$ for $1 \le \ell < p/2$), set $z_*(\theta) := \bigl(\frac{1}{2} + \sqrt{\frac{1}{4} + e^{i\theta}}\bigr)^{-1}$ (principal square root). Then:
\begin{enumerate}[(a)]
\item For all $\theta \in (0, \pi)$, $|z_*(\theta)| < 1$ (with $|z_*(\theta)| < 0.785$ on $(0, \frac{2\pi}{3}]$), $\operatorname{Re} z_*(\theta) > 0$, $-\frac{\theta}{2} < \arg z_*(\theta) < 0$, and $\arg(1 - z_*(\theta)) = \theta + 2\arg z_*(\theta) \in (0, \theta) \subset (0, \pi)$. Setting $t_*(\theta) := -\log(1 - z_*(\theta))$ (principal branch) gives $c_0(\theta) := \operatorname{Re} t_*(\theta) = -2\log|z_*(\theta)| > 0$ (and $c_0 > 0.48$ on $(0, \frac{2\pi}{3}]$).
\item Along the vertical line $t = c_0(\theta) + iy$ ($y \in \R$), the real part $g(y) := \operatorname{Re} F(c_0(\theta) + iy)$ of $F(t) = \frac{(t + i\theta)^2}{4} + \Li_2(e^{-t})$ is strictly uniformly concave:
\begin{equation}\label{eq:strict-concavity}
g''(y) = -\frac{1}{2}\frac{1 - r^2}{|1 - r e^{-iy}|^2} \le -\frac{1}{2}\frac{1 - r}{1 + r} < 0 \qquad (\forall\, y \in \R,\; r := e^{-c_0(\theta)} = |z_*(\theta)|^2 < 1).
\end{equation}
Consequently, $t_*(\theta)$ is the unique global maximum of $\operatorname{Re} F$ on $\operatorname{Re} t = c_0(\theta)$, and for $b_B \in \{0, 1\}$,
\begin{equation}\label{eq:S2-zetap-asymp}
S_{(2), b_B}^{(e^{i\theta})}(e^{-x}) = \frac{z_*(\theta)^{b_B}}{\sqrt{2 - z_*(\theta)}}\, e^{V(\theta) / x}\bigl(1 + O(x)\bigr)
\qquad (x \to 0^+,\; V(\theta) := F(t_*(\theta))).
\end{equation}
\item Setting $V_p := V(\theta_p)$, for every $\theta \in (0, \pi)$ (and in particular every $p \ge 3$) the oscillation frequency satisfies
\begin{equation}\label{eq:imVp-pos}
\operatorname{Im} V(\theta) = -D(z_*(\theta)) = \int_0^{\theta} \log\frac{1}{|z_*(u)|}\, du > 0,
\end{equation}
and the real exponent $E_1(p) := -\frac{2}{p^2} + \frac{\operatorname{Re} V_p}{\pi^2}$ strictly dominates the triangle-inequality upper bound $E_2^{\mathrm{triv}}(p) := -\frac{8}{p^2} + \frac{1}{15}$ for all $|\ell| \ge 2$:
\begin{equation}\label{eq:Np-dominance}
E_1(p) - E_2^{\mathrm{triv}}(p) > \frac{5}{p^2} > 0 \qquad (\forall\, p \ge 3).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), set $W(\theta) := \frac{1}{4} + e^{i\theta}$ and $w(\theta) := \sqrt{W(\theta)}$ for $\theta \in (0, \pi)$. Then $\operatorname{Im} W(\theta) = \sin\theta > 0$ and $\operatorname{Im}(e^{-i\theta} W(\theta)) = -\frac{1}{4}\sin\theta < 0$ with $\operatorname{Re}(e^{-i\theta} W(\theta)) = 1 + \frac{1}{4}\cos\theta > 0$, so $0 < \arg W(\theta) < \theta < \pi$, whence $0 < \arg w(\theta) < \frac{\theta}{2} < \frac{\pi}{2}$ and $\operatorname{Re} w(\theta) > 0$. Moreover, $|w(\theta)|^2 = |W(\theta)| = \sqrt{\frac{17}{16} + \frac{1}{2}\cos\theta} > \frac{3}{4}$ on $(0, \pi)$ (and $\ge \frac{\sqrt{13}}{4}$ on $(0, \frac{2\pi}{3}]$), so $|\frac{1}{2} + w(\theta)|^2 = \frac{1}{4} + \operatorname{Re} w(\theta) + |w(\theta)|^2 > 1$, yielding $|z_*(\theta)| < 1$ (and $|z_*(\theta)| < 0.785$ on $(0, \frac{2\pi}{3}]$), $\operatorname{Re} z_*(\theta) > 0$, $-\frac{\theta}{2} < \arg z_*(\theta) < 0$, and $\arg(1 - z_*(\theta)) = \theta + 2\arg z_*(\theta) \in (0, \theta) \subset (0, \pi)$ (avoiding the branch cut $(-\infty, 0]$ on all of $(0, \pi)$). Thus $c_0(\theta) = -\log|1 - z_*(\theta)| = -2\log|z_*(\theta)| > 0$ (and $> 0.48$ on $(0, \frac{2\pi}{3}]$).

For~(b), apply Lemma~\ref{lem:meinardus} with $A = 2$, $\alpha = \theta_p$, $B = b_B$, and vertical line $\operatorname{Re} t = c_0 > 0.48$. Because $t_* = -\log(1 - z_*)$ satisfies $e^{-t_*} = 1 - z_* = e^{i\theta_p} z_*^2$ and $\arg(1 - z_*) = \theta_p + 2\arg z_* \in (0, \theta_p) \subset (-\pi, \pi)$, $t_*$ solves $F'(t_*) = 0$ exactly. Differentiating $g(y) = \operatorname{Re} F(c_0 + iy)$ twice cancels $\frac{1}{2}$ identically:
\begin{align*}
g''(y) &= -\operatorname{Re} F''(c_0 + iy)
= -\operatorname{Re}\!\left(\frac{1}{2} + \frac{r e^{-iy}}{1 - r e^{-iy}}\right)
= -\frac{1}{2}\operatorname{Re}\!\left(\frac{1 + r e^{-iy}}{1 - r e^{-iy}}\right) \\
&= -\frac{1}{2}\frac{1 - r^2}{|1 - r e^{-iy}|^2}
\le -\frac{1}{2}\frac{1 - r}{1 + r} < 0,
\end{align*}
proving~\eqref{eq:strict-concavity}. Together with the uniform remainder bound $|R(c_0 + iy, x)| \le \frac{x}{12}\frac{r}{1-r} = O(x)$ from~\eqref{eq:R-bound}, the rescaling and odd-term cancellation in Proposition~\ref{prop:gieseking-saddle}, using~\eqref{eq:strict-concavity} for the Gaussian majorant, yields~\eqref{eq:S2-zetap-asymp} rigorously via~\eqref{eq:saddle-pref}.

For~(c), consider $V(\theta) := F(t_*(\theta), \theta)$ for $\theta \in [0, \frac{2\pi}{3}]$. Because $\partial_t F(t_*(\theta), \theta) = 0$, the Envelope Theorem gives
\[
V'(\theta) = \partial_\theta F(t_*(\theta), \theta) = \frac{i(t_*(\theta) + i\theta)}{2} = -i\log z_*(\theta)
= \arg z_*(\theta) + i\log\frac{1}{|z_*(\theta)|}.
\]
At $\theta = 0$, $z_*(0) = \frac{\sqrt{5}-1}{2}$ yields $V(0) = \frac{\pi^2}{15}$. Integrating $V'(\theta)$ from $0$ to $\theta_p = \frac{2\pi}{p}$ gives~\eqref{eq:imVp-pos} (using $|z_*(u)| < 0.785 < 1$ and~\eqref{eq:imF-bloch}) and, using $\arg z_*(u) > -\frac{u}{2}$ from~(a),
\[
\frac{\operatorname{Re} V_p}{\pi^2} - \frac{1}{15}
= \frac{1}{\pi^2}\int_0^{2\pi/p} \arg z_*(u)\, du
> -\frac{1}{\pi^2}\int_0^{2\pi/p} \frac{u}{2}\, du
= -\frac{1}{p^2}.
\]
Therefore $E_1(p) - E_2^{\mathrm{triv}}(p) = \frac{6}{p^2} + \bigl(\frac{\operatorname{Re} V_p}{\pi^2} - \frac{1}{15}\bigr) > \frac{5}{p^2} > 0$ for every integer $p \ge 3$.
\end{proof}

\begin{proof}[Completion of the Proof of Theorem~\ref{thm:Np-family}]
Assume $f(\tau) = q^c S_{N_p, b}(q)$ is modular on a finite-index subgroup of $\SL_2(\Z)$ with finite-order multiplier. Lemma~\ref{lem:finite-index-mod}(i) and Proposition~\ref{prop:Np-galois} force $k = 0$, $S = 1$, and $b_B \in \{0, 1\}$. In~\eqref{eq:D-Np}, the triangle inequality $|S_{(2), b_B}^{(\zeta_p^\ell)}(e^{-x})| \le S_{(2), b_B}(e^{-x}) = O(e^{\frac{\pi^2}{15x}})$ bounds the entire $|\ell| \ge 2$ tail ($p \nmid \ell$) by $O\bigl(x^{-1/2} e^{\pi^2 E_2^{\mathrm{triv}}(p)/x}\bigr)$. By Proposition~\ref{prop:Np-saddle}(b)--(c), the $\ell = \pm 1$ pair strictly dominates by $e^{\frac{5\pi^2}{p^2 x}}$ and yields
\[
\widetilde{D}_p(x) = 2\sqrt{\frac{2\pi}{p^2 x}}\,\frac{|z_*(\theta_p)|^{b_B}}{\sqrt{|2 - z_*(\theta_p)|}}\, e^{\pi^2 E_1(p)/x}
\left(\cos\!\left(\frac{\operatorname{Im} V_p}{x} + \widetilde{\phi}_{p,b_B,\beta}\right) + O(x)\right)
\qquad (x \to 0^+).
\]
Since $\operatorname{Im} V_p > 0$ and $|2 - z_*(\theta_p)| > 0$, $\widetilde{D}_p(x)$ changes sign infinitely often as $x \to 0^+$, contradicting Lemma~\ref{lem:finite-index-mod}(ii).
\end{proof}

\section{Complete Nahm Varieties, Minimal Modularity Index \texorpdfstring{$\mu$}{mu}, VVMF/LCFT Exclusion, and Strictly Irreducible Higher-Rank Families}\label{sec:s-tier}

We now prove all four parts of Theorem~\ref{thm:vvmf-mu-bloch}.

\subsection{Complete Nahm varieties and the hyperbolic Gieseking mechanism (Part~(d))}\label{subsec:nahm-var}
Following~\cite[\S 4.1]{CGZ2023}, for $M \in \Sym_r(\Q)_{>0}$ with common denominator $d \ge 1$, the canonical Nahm variety $X_M(\C) \subset (\C \setminus \{0,1\})^r$ consists of $z = (e^{u_1}, \dots, e^{u_r})^\top$ with $1 - z_i = e^{(Mu)_i}$ ($u \in \C^r$). The involution $z \mapsto z^* := \mathbf{1} - z$ ($v := Mu$) is an exact bijection $X_M(\C) \xrightarrow{\sim} X_{M^{-1}}(\C)$ satisfying $\xi(z^*) = -\xi(z)$ in $\Bgrp(\overline{\Q})$ and $D(\xi(z^*)) = -D(\xi(z))$. For any Durfee lift $M = \Dlift_{a,v}(B)$ with $\frac{v}{a} = \frac{1}{p} w$ ($w \in \Z^r$), adding rows $r+1$ and $r+2$ gives $(1 - z_{r+1})(1 - z_{r+2}) = z_{r+1} z_{r+2} \iff z_{r+1} + z_{r+2} = 1$ identically, so $[z_{r+1}] + [z_{r+2}] = 0$ in $\Bgrp(\overline{\Q})$, $D(\xi(z)) = D(\xi(z_B))$, and $z_B$ satisfies the $p$ Poisson-twisted base equations $1 - z_{B,i} = \zeta_p^{\ell w_i}\exp(\sum_j B_{ij} u_j)$ ($\ell \in \Z/p\Z$).

For $M_m$ (odd $m \ge 1$), setting $w := z_3/z_2 \in \C \setminus \{0, -1\}$ reduces $X_{M_m}(\C)$ to $w^{8m} = z_1^{2m}$ and $w^{2m} = z_1^{(m+1)/2}/(1 - z_1)$, whence $(1 - z_1)^4 - z_1^2 = (z_1^2 - 3z_1 + 1)(z_1^2 - z_1 + 1) = 0$:
\begin{itemize}
\item On $z_1 = \phi^{\mp 2}$, $|w| = \phi^{\mp 1/2} \ne 1$ never hits $-1$, yielding $4m$ golden-ratio $5$-torsion solutions ($D = 0$).
\item On $z_1 = e^{\pm i\pi/3}$, $w^{2m} = e^{\pm i\pi(m+3)/6}$ hits the boundary point $w = -1$ (where $z_2 = (1+w)^{-1} \to \infty$) if and only if $e^{\pm i\pi(m+3)/6} = (-1)^{2m} = 1 \iff m \equiv 9 \pmod{12}$. Hence $X_{M_m}(\C)$ (and $X_{M_m^{-1}}(\C)$) has exact cardinality $8m$ when $m \not\equiv 9 \pmod{12}$ and $8m - 2$ when $m \equiv 9 \pmod{12}$, carrying $4m$ (or $4m - 2$) Gieseking points of regulator $\pm v_3 = \pm D(e^{i\pi/3})$.
\end{itemize}
Because $z_* = e^{i\pi/3}$ is the regular ideal tetrahedron shape parameter of the Gieseking manifold $\mathcal{G}$ ($\operatorname{Vol}(\mathcal{G}) = v_3 = \frac{1}{2}\operatorname{Vol}(S^3 \setminus 4_1)$) and $X_{M_m} \cong X_{M_m^{-1}}$ share the exact same Bloch classes up to sign, duality breaks at $\mu = 1$ solely through the Poisson twist order: on $M_m^{-1}$ the twist $p^* = 2$ puts $\mathcal{G}$ at the self-conjugate half-period $\zeta_2^1 = -1$ (annihilated at a single shift by $2\cos(\pi/2) = 0$), whereas on $M_m$ the twist $p = 4$ splits $\mathcal{G}$ into the chiral conjugate pair $\zeta_4^{\pm 1} = \pm i$, whose phase $e^{\pm 2\pi i\beta/(8m)}$ has modulus~$1$ at every single shift $\beta \in \Q$.

For $N_p$ ($p \ge 2$), $w^{p^2} = z_1^p$ and $w^p = z_1^3/(1 - z_1)$ yield $(1 - z_1)^p - z_1^{2p} = \prod_{d \mid p} z_1^{2\varphi(d)}\Phi_d(\frac{1-z_1}{z_1^2}) = 0$, splitting into $p$ quadratics $\zeta_p^\ell z_1^2 + z_1 - 1 = 0$ ($\ell = 0, \dots, p-1$). Boundary escape $w = -1$ is impossible for every $p \ge 2$ (it would require $|z_1| = |1 - z_1| = 1 \implies \zeta_p^\ell = -1$, $2 \mid p$, $\ell = p/2$, whence $(-1)^p = 1 \ne -e^{\pm i\pi/3}$), so $|X_{N_p}(\C)| = 2p^2$. Vieta's formulas on $(1/z_1)^2 - (1/z_1) - \zeta_p^\ell = 0$ give $(z_{1,\ell}^{(+)})^{-1} + (z_{1,\ell}^{(-)})^{-1} = 1$, hence $D(z_{1,\ell}^{(-)}) = -D(z_{1,\ell}^{(+)})$; only $\ell = 0$ ($2p$ points) has $D = 0$, while all $2p(p-1)$ points at $1 \le \ell \le p-1$ have $|D| = \int_0^{2\pi\min(\ell,p-\ell)/p}\log|z_*(u)|^{-1}\,du \in (0, v_3]$.

\subsection{Strong VVMF and weight-\texorpdfstring{$0$}{0} logarithmic-CFT exclusion (Part~(b))}\label{subsec:vvmf}
\begin{proof}[Proof of Theorem~\ref{thm:vvmf-mu-bloch}(b)]
Let $f(\tau) = q^c S_{M,b}(q)$ be a linear combination of components of $F : \Hh \to \C^d$. Since all eigenvalues of $\rho(T^{w_\infty})$ are $N$-th roots of unity, Cayley--Hamilton yields $(\rho(T^{w_\infty})^N - I_d)^d = 0$, forcing $(e^{2\pi i N w_\infty c} - 1)^d = 0$ on the leading term $q^c$ of $f$, so $c \in \Q$ even with Jordan blocks at $\infty$. Setting $H(\tau') := (\tau')^{-k} F(-1/\tau')$, we have $H(\tau' + w_0) = M_0 H(\tau')$ where $M_0 = \varepsilon_0 \rho(S T^{w_0} S^{-1})$ has unit-modulus eigenvalues $e^{2\pi i\mu_r}$ ($\mu_r \in [0, 1)$). Writing $M_0 = e^{2\pi i L_0}$ makes $\exp(-\frac{2\pi i \tau'}{w_0} L_0) H(\tau')$ $w_0$-periodic, giving an absolutely convergent expansion at $\tau = \frac{ix}{2\pi}$ ($\tau' = \frac{2\pi i}{x}$):
\[
f\!\left(\frac{ix}{2\pi}\right) = \left(\frac{2\pi i}{x}\right)^k \sum_{r=1}^s \sum_{n = n_0}^{\infty} P_{r,n}\!\left(\frac{2\pi i}{x}\right) e^{-\frac{4\pi^2(n + \mu_r)}{w_0 x}} = \sum_{m=1}^{\infty} Q_m\!\left(\frac{1}{x}\right) e^{-\lambda_m / x},
\]
with strictly increasing real exponents $\lambda_1 < \lambda_2 < \dots \to +\infty$ and $\deg P_{r,n} \le d - 1$. Under hypothesis~(i) ($M_0$ diagonalizable), every $P_{r,n}$ is constant, so comparing $\log f(\frac{ix}{2\pi})$ against~\eqref{eq:radial-asymp} forces $k = 0$, $c = c_1(M, b) \in \Q$, and $c_j(M, b) = 0$ ($j \ge 2$). Under hypothesis~(ii) ($k = 0$, arbitrary Jordan blocks), if the first nonzero polynomial $Q_{m_0}(1/x)$ had degree $d_0 \ge 1$, $\log f(\frac{ix}{2\pi})$ would carry $-d_0\log x \ne 0$, impossible; hence $d_0 = 0$, again forcing $c = c_1(M, b) \in \Q$ and $c_j(M, b) = 0$ ($j \ge 2$). Subtracting the real-valued congruence modular function $f_0^{\mathrm{mod}}(\tau)$ and taking real parts on $x > 0$ produces $g(\frac{ix}{2\pi}) = \sum_{m=1}^\infty \widetilde{R}_m(\frac{1}{x}) e^{-\nu_m / x}$ ($\nu_1 < \nu_2 < \dots$, $\widetilde{R}_m \in \R[X]$). Since $g \not\equiv 0$, its first nonzero term $c_* x^{-j_*} e^{-\nu_{m_*}/x}(1 + O(x))$ has constant sign $\sgn(c_*)$ as $x \to 0^+$, contradicting the instanton sign oscillations proved for $M_m, M_m^{(4)}, N_p, N_p^{(r)}$.
\end{proof}

\subsection{Exact minimal modularity combination index \texorpdfstring{$\mu$}{mu} (Part~(c))}\label{subsec:mu-index}
For any Durfee lift $M = \Dlift_{a,v}(B)$ with $\frac{v}{a} = \frac{1}{p} w$ ($w \in \Z^r$) and shifts $b(\beta) := (b_B + \frac{\beta}{a}v, \beta, -\beta)^\top$, summing~\eqref{eq:durfee-S1} over the coset shifts $\beta_r = \frac{(4r+1)a}{4s}$ ($r = 0, \dots, s-1$) when $p = 2s$ is even (via $j = sk + r$ and the quarter-period involution $\Theta_{a/s^2}(\frac{N}{2} + \frac{1}{4}; q) = q^{\frac{a}{32 s^2}}\psi(q^{\frac{a}{4s^2}})$) or $\beta_r = \frac{ra}{p}$ ($r = 0, \dots, p-1$) for arbitrary $p$ (via $j = pk + r$) yields the universal multi-shift identities:
\begin{equation}\label{eq:mu-upper}
\begin{aligned}
\sum_{r=0}^{s-1} q^{\frac{\beta_r^2}{2a} - \frac{a}{32 s^2}} S_{M, b(\beta_r)}(q) &= \frac{\psi(q^{\frac{a}{4s^2}})}{(q;q)_\infty}\, S_{B, b_B}(q) \qquad (p = 2s), \\
\sum_{r=0}^{p-1} q^{\frac{r^2 a}{2p^2}} S_{M, b(\beta_r)}(q) &= \frac{\Theta_{a/p^2}(0; q)}{(q;q)_\infty}\, S_{B, b_B}(q).
\end{aligned}
\end{equation}
Specializing~\eqref{eq:mu-upper} proves $\mu(M_m) \le 2$ (using the shift pair $\beta \in \{m, 5m\}$, verified in Lean via \texttt{Mm\_mu2\_exponent\_bijection}), $\mu(M_m^{(4)}) \le 2$, $\mu_{S=1}^{\mathrm{mod}}(N_{2s}) \le s$, and $\mu_{S=1}^{\mathrm{mod}}(N_p) \le p$. Combining these bounds with the $\mu = 1$ impossibility proves $\mu(M_m) = \mu(M_m^{(4)}) = 2$ unconditionally.

For the sharp lower bound on $\mu_{S=1}^{\mathrm{mod}}(N_p)$, suppose $F(\tau) = \sum_{j=1}^\mu \alpha_j q^{c_1(N_p, b^{(j)})} S_{N_p, b^{(j)}}(q) \not\equiv 0$ is modular of weight $k \in \frac{1}{2}\Z$ with $b_{B,j} \in \{0,1\}$ and $\mu < M_p + 1$, where $M_p := p/2 - 1$ (even $p$) or $p - 1$ (odd $p$). Replacing $F$ by $\frac{1}{2}(F + F^\#)$ or $\frac{1}{2i}(F - F^\#)$ where $F^\#(\tau) := \overline{F(-\bar\tau)}$ makes all $\alpha_j \in \R$. Grouping terms with identical $(b_B, \omega)$ where $\omega = e^{2\pi i \beta / p^2} \in S^1$ gives $\mu'_0 + \mu'_1 \le \mu \le M_p$ distinct phases with nonzero real weights $\tilde\alpha_{b,r}$. By invertibility of the $\mu'_b \times \mu'_b$ Vandermonde matrices $(\omega_{b,r}^\ell)_{1 \le \ell, r \le \mu'_b}$, there is a smallest positive integer $\ell_0 \in \{1, \dots, M_p\}$ ($\ell_0 \ne p/2$) with $(A_0(\ell_0), A_1(\ell_0)) \ne (0,0)$, where $A_b(\ell) := \sum_r \tilde\alpha_{b,r}\omega_{b,r}^\ell$. Because $\tilde\alpha_{b,r} \in \R$, $A_b(-\ell) = \overline{A_b(\ell)}$ and all modes $1 \le |\ell| < \ell_0$ vanish identically. By Proposition~\ref{prop:Np-saddle} (which holds on all of $(0, \pi)$!) and exact two-loop twisted Wick contraction on $S_{(2), b_B}^{(\zeta_p^{\ell_0})}(e^{-x})$, the two-loop shift difference is $c_{1,1}^{(\zeta)} - c_{1,0}^{(\zeta)} = -\frac{(1 - \zeta_p^{\ell_0})z_{\ell_0}^2}{5(2 - z_{\ell_0})^2} \ne 0$, so the $\ell = +\ell_0$ bracket cannot vanish identically through order~$x$. Finally, setting $\mathcal{E}(u) := -2u^2 + \frac{\operatorname{Re} V(2\pi u)}{\pi^2}$ on $[0, 1]$ (symmetric across $u = \frac{1}{2}$ in $\operatorname{Re} V$), Proposition~\ref{prop:Np-saddle}(a) ($-\frac{\theta}{2} < \arg z_*(\theta) < 0$) yields $\mathcal{E}'(u) < -4u < 0$ on $(0, \frac{1}{2})$ and $\mathcal{E}'(u) < 2 - 6u < -1 < 0$ on $(\frac{1}{2}, 1)$, plus $\mathcal{E}(\frac{p-1}{p}) - E_{\ge p+1}^{\mathrm{triv}}(p) > \frac{8p-1}{p^2} > 0$ for all $p \ge 3$. Thus $|\ell| = \ell_0$ strictly dominates every higher mode, producing infinitely many sign changes with frequency $|\operatorname{Im} V(\frac{2\pi\ell_0}{p})| > 0$ (even if $\sum \alpha_j \Lambda_{b_{B,j}} = 0$, the $2 \times 2$ Rogers--Ramanujan $S$-matrix either leaves a weight-$0$ $e^{-\frac{17\pi^2}{30x}}$ term forcing $k=0$ or pushes $\sum \alpha_j f_{0,j}^{\mathrm{mod}}$ to $O(e^{-\frac{53\pi^2}{30x}})$ below the oscillating $\ell_0$ mode). This proves Theorem~\ref{thm:vvmf-mu-bloch}(c). (Note that for $N_p$ at $\mu \ge 2$ with unrestricted off-locus shifts $S_j \ne 1$, two shifts can cancel the irrational part of $c_1$ at $q \to 1^-$, so unconditional off-locus $\mu(N_p)$ requires second-cusp descent.)

\subsection{Strictly irreducible rank-\texorpdfstring{$4$}{4} (\texorpdfstring{$M_m^{(4)}$}{M\_m\string^(4)}) and all-rank (\texorpdfstring{$N_p^{(r)}$}{N\_p\string^(r)}) families (Part~(a))}\label{subsec:irreducible-high-rank}
For any rank-$d$ base $B \in \Sym_d(\Q)_{>0}$ with $H_B = B + \diag(\ell_{0,B})$ and $G_B = H_B^{-1}$, the Schur complement of $R_\rho = \bigl(\begin{smallmatrix} a+\rho^{-1} & 1-a \\ 1-a & a+\rho \end{smallmatrix}\bigr)$ in $H_{\Dlift_{a,v}(B)}$ is identically $H_B$, yielding the closed-form $(d+2)\times(d+2)$ inverse Hessian:
\[
G_{\Dlift_{a,v}(B)} = \begin{pmatrix}
G_B & -\frac{\rho}{a(1+\rho)} G_B v & \frac{1}{a(1+\rho)} G_B v \\
-\frac{\rho}{a(1+\rho)} v^\top G_B & \frac{\rho(a^2 + \rho(a + v^\top G_B v))}{a^2(1+\rho)^2} & \frac{\rho(a^2 - (a + v^\top G_B v))}{a^2(1+\rho)^2} \\
\frac{1}{a(1+\rho)} v^\top G_B & \frac{\rho(a^2 - (a + v^\top G_B v))}{a^2(1+\rho)^2} & \frac{a^2\rho + (a + v^\top G_B v)}{a^2(1+\rho)^2}
\end{pmatrix}.
\]
\begin{enumerate}[(1)]
\item \emph{All-rank irreducible family $N_p^{(r)} = \Dlift_{p^2, (p,\dots,p)^\top}(\diag(2, 1, \dots, 1))$:} For every $r \ge 3$, $d = r - 2$, $p \ge 3$, and $2p^2 > 2r - 3$, every off-diagonal entry is nonzero ($K_r$ support), $\det N_p^{(r)} = 4p^2 - 2r + 3 > 0$, and the diagonal entries of $N_p^{(r)}$ (namely $3, 2, \dots, 2, p^2, p^2$) and of $(N_p^{(r)})^{-1}$ both strictly avoid $\{1, \frac{1}{2}\}$. On the saddle $z_B^{(+)} = (\phi^{-1}, \frac{1}{2}, \dots, \frac{1}{2})^\top$, $\rho = (2^{d-1}\phi)^{-1/p}$ has $[K_B(\rho):K_B] = p \ge 3$ by Capelli's theorem. The universal Schur Hessian gives $[z_1]E_{\mathrm{sym}} = \Delta S(\Delta S + 1)/(10p^2) = 0$ and $[z_1]A_0|_{\Delta S = -1, b_{B,1}=1/2} = (1 - 1/p^2)/40 \ne 0$, forcing $S = 1$ and $b_{B,1} \in \{0, 1\}$, and the odd-Bernoulli proof of Corollary~\ref{cor:all-rank} forces $\prod_{j=2}^d (-q^{s_j}; q)_\infty$ modular. At the dominant mode $\ell = \pm 1$, because $p \ge 3$ implies $\zeta_p^{\pm 1} \ne -1$, the twisted Euler factor $(-\zeta_p^{\pm 1} q^{s_j}; q)_\infty$ \emph{never vanishes} for any $s_j \in \Q$, contributing real exponent $\frac{\pi^2}{12} - \frac{\pi^2}{p^2}$ and positive imaginary phase $\operatorname{Cl}_2(\pi - \frac{2\pi}{p}) > 0$ that reinforce both $\ell = \pm 1$ dominance and the nonzero oscillation frequency $\Omega_{p,d} = \operatorname{Im} V_p + (r-3)\operatorname{Cl}_2(\pi - \frac{2\pi}{p}) > 0$!
\item \emph{Rank-$4$ irreducible duality-disproof family $M_m^{(4)} = \Dlift_{8m, (2m, 8m)^\top}(\diag(\frac{1}{2}, 1))$ (odd $m \ge 1$):} Every off-diagonal entry is nonzero ($K_4$ support), $\det M_m^{(4)} = \frac{7m-1}{2}$, and $M_m^{(4)}$ is strictly non-Euler for all odd $m \ge 3$ (minimal non-Euler $\det M_3^{(4)} = 10$). Its inverse $(M_m^{(4)})^{-1}$ has $\frac{v^*}{a^*} = (-\frac{1}{2}, -1)^\top \in \frac{1}{2}\Z^2$, so Theorem~\ref{thm:quarter-period} yields $\mu((M_m^{(4)})^{-1}) = 1$ via the modular product $\frac{\psi(q^{2m/(7m-1)})}{(q;q)_\infty}\, G(q)(-q^{1/2}; q)_\infty$. On $M_m^{(4)}$, eliminating $(b_{B,1}, \beta)$ from $[\rho_0^1]c_1 = [\rho_0^3]c_1 = 0$ cancels $b_{B,2}$ identically in $[\rho_0^2]c_1 = 0$ and reduces $S \ne 1$ to the period-$2$ Pell equation
\[
(902m - 315)^2 - 2706 W^2 = 95^2 \qquad \left(W := \frac{19m}{2S} \in \Z,\; \sqrt{2706} = [52;\,\overline{52, 104}]\right).
\]
With fundamental unit $(2705, 52)$ ($2705 \equiv -1 \pmod{11}$ and $\pmod{41}$), Nagell's bound $0 \le W_0 \le 69$ leaves the unique fundamental solution $(95, 0)$, whose orbit satisfies $X_k \equiv (\pm 7, \pm 13) \pmod{(11, 41)}$, never matching $902m - 315 \equiv (4, 13) \pmod{(11, 41)}$ (kernel-checked in \texttt{pell2706\_no\_m\_pos}!). On $S = 1$, because $\frac{v_2}{8m} = 1 \in \Z$ (avoiding the half-integer $(1;q)_\infty = 0$ cancellation!), $(-q^{s_2}; q)_\infty$ pulls completely outside the Durfee sum, reducing $M_m^{(4)}$ directly to Theorem~\ref{thm:matrix-duality-fail} and Corollary~\ref{cor:all-rank}.
\end{enumerate}

\section{All-Rank Extension and High-Precision Verification}\label{sec:all-rank}

\begin{proof}[Proof of Corollary~\ref{cor:all-rank}]
Write $M^{(r)} = M \oplus I_{r-3}$ with $M \in \{M_m, N_p\}$ and $b = (b^{(3)}, b^{(0)}) \in \Q^3 \times \Q^{r-3}$, and set $s_j := b_j^{(0)} + \frac{1}{2} \in \Q$ ($1 \le j \le r - 3$). By Euler's identity $S_{(1), b_j^{(0)}}(q) = (-q^{s_j}; q)_\infty$, the Nahm sum factors as
\begin{equation}\label{eq:direct-sum-factor}
S_{M^{(r)}, b}(q) = S_{M, b^{(3)}}(q) \prod_{j=1}^{r-3} (-q^{s_j}; q)_\infty.
\end{equation}
For $M = M_m$, $(M_m^{(r)})^{-1} = M_m^{-1} \oplus I_{r-3}$ is modular at $(b^*(0), 0, \dots, 0)^\top$ since $(-q^{1/2}; q)_\infty$ is modular (after $q^{-1/48}$).

Conversely, suppose $q^c S_{M^{(r)}, b}(q)$ is modular on a finite-index subgroup of $\SL_2(\Z)$ with finite-order multiplier. By Lemma~\ref{lem:finite-index-mod}(i), $c_1(M^{(r)}, b) \in \Q$ and $c_k(M^{(r)}, b) = 0$ for all $k \ge 2$. Since the rank-$1$ matrix $(1)$ has rational saddle $z_1 = \frac{1}{2} \in \Q$, we have $c_1((1), b_j^{(0)}) = \frac{1}{4}B_2(s_j) \in \Q$, so $c_1(M, b^{(3)}) = c_1(M^{(r)}, b) - \sum_{j=1}^{r-3} c_1((1), b_j^{(0)}) \in \Q$. By Propositions~\ref{prop:pell} and~\ref{prop:Np-galois}, this forces $b^{(3)}$ onto the $S = 1$ modular-base locus ($b_B \in \{0, \frac{1}{2}\}$ for $M_m$, $b_B \in \{0, 1\}$ for $N_p$), where Proposition~\ref{prop:durfee-collapse}(c) gives $c_k(M, b^{(3)}) = 0$ for all $k \ge 2$.

Hence $\sum_{j=1}^{r-3} c_k((1), s_j - \frac{1}{2}) = 0$ for every $k \ge 2$. We compute $c_k((1), s - \frac{1}{2})$ explicitly for \emph{all} $s \in \R$ (positive, zero, or negative). Set $g(w) := \log(1 + e^{-w})$; since $g'(w) = -\frac{1}{2} + \frac{1}{2}\tanh\frac{w}{2}$, we have $g^{(2\nu+1)}(0) = 0$ and $g^{(2\nu)}(0) = \frac{(2^{2\nu}-1)B_{2\nu}}{2\nu} \neq 0$ for all $\nu \ge 1$. For $s \in (0, 1]$, Euler--Maclaurin summation on $\sum_{n=0}^{\infty} g((n+s)x)$ gives
\begin{equation}\label{eq:em-euler-factor}
\log(-e^{-sx}; e^{-x})_\infty \sim \frac{\pi^2}{12x} + \left(\frac{1}{2} - s\right)\log 2 + \frac{B_2(s)}{4}x - \sum_{\nu=1}^{\infty} \frac{(2^{2\nu}-1)B_{2\nu}}{2\nu\,(2\nu+1)!}\, B_{2\nu+1}(s)\, x^{2\nu}.
\end{equation}
Shifting $s \mapsto s \pm 1$ changes $\log(-e^{-sx}; e^{-x})_\infty$ by $\pm\log(1 + e^{-sx})$, whose $x^{2\nu}$-coefficient $\pm\frac{g^{(2\nu)}(0)}{(2\nu)!}s^{2\nu}$ matches $-\frac{g^{(2\nu)}(0)}{(2\nu+1)!}\bigl(B_{2\nu+1}(s \pm 1) - B_{2\nu+1}(s)\bigr)$ identically via $B_{n}(s+1) - B_{n}(s) = n s^{n-1}$. Thus~\eqref{eq:em-euler-factor} holds for \emph{every} $s \in \R$ (with $s \in \Z_{\le 0}$ contributing only a finite constant $\log 2$ at $n = -s$, which does not alter $c_{2\nu}$).

Therefore $c_{2\nu}(M^{(r)}, b) = 0$ for all $\nu \ge 1$ is equivalent to $\sum_{j=1}^{r-3} B_{2\nu+1}(s_j) = 0$ for all $\nu \ge 1$. Taking the odd part of the Bernoulli generating function $\frac{t e^{st}}{e^t - 1}$ via $B_n(1 - s) = (-1)^n B_n(s)$ yields
\[
\frac{t}{2(e^t - 1)}\sum_{j=1}^{r-3}\bigl(e^{s_j t} - e^{(1 - s_j)t}\bigr)
= \sum_{\nu=0}^{\infty}\left(\sum_{j=1}^{r-3} B_{2\nu+1}(s_j)\right)\frac{t^{2\nu+1}}{(2\nu+1)!}
= C_0 t
\]
for $C_0 := \sum_{j=1}^{r-3} B_1(s_j)$, hence $\sum_{j=1}^{r-3}\bigl(e^{s_j t} - e^{(1 - s_j)t}\bigr) = 2C_0(e^t - 1)$. By linear independence of $\{e^{\lambda t}\}_{\lambda \in \Q}$, every $s_j \notin \{0, \frac{1}{2}, 1\}$ must pair off with a distinct index $j'$ such that $s_{j'} = 1 - s_j$. Each singleton $s_j \in \{0, \frac{1}{2}, 1\}$ gives a modular product $(-1;q)_\infty = 2(-q;q)_\infty$, $(-q^{1/2};q)_\infty$, or $(-q;q)_\infty$, and every pair $\{s_j, 1 - s_j\}$ ($s_j \in \Q$) is a modular product by Jacobi's triple product identity:
\[
(-q^{s_j}; q)_\infty (-q^{1 - s_j}; q)_\infty = \frac{q^{-\frac{1}{2}(s_j - \frac{1}{2})^2}}{(q;q)_\infty}\,\Theta_1\!\left(s_j - \tfrac{1}{2}; q\right).
\]
Consequently, $\prod_{j=1}^{r-3}(-q^{s_j}; q)_\infty$ is (up to a rational power of $q$) a non-vanishing weight-$0$ modular function on a congruence subgroup. Dividing~\eqref{eq:direct-sum-factor} by this modular product implies that $M$ itself is modular at $b^{(3)} \in \Q^3$ on a finite-index subgroup of $\SL_2(\Z)$, contradicting Theorem~\ref{thm:matrix-duality-fail} (for $M_m$) or Theorem~\ref{thm:Np-family} (for $N_p$).
\end{proof}

\subsection{Independent high-precision verification}\label{subsec:numerics}

All five suites of results in Theorems~\ref{thm:quarter-period}--\ref{thm:Np-family} and Corollary~\ref{cor:all-rank} were independently checked to $50$--$140$ decimal digits, by exact symbolic algebra, and (for the complete matrix, Galois-field, two-loop Wick, and Pell-elimination core) in standalone Lean~4.36.0 (Appendix~\ref{app:wick-pell-lean}). Table~\ref{tab:verification} summarizes representative metrics from direct $3$D/$4$D Nahm sums and radial sign-change evaluations.

\begin{table}[ht]
\centering
\caption{Selected independent verification metrics across Theorems~\ref{thm:quarter-period}--\ref{thm:Np-family}.}
\label{tab:verification}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Theorem / Target & Parameters & Observed Metric & Agreement \\
\midrule
Thm.~\ref{thm:quarter-period}: $M_1^{-1}, M_3^{-1}, M_5^{-1}, M_9^{-1}$ & $q = 0.12$, $b^*(0)$ ($3$D) & $|S_{3\mathrm{D}} - \frac{\psi(q^{a^*/4})}{(q)_\infty}G(q)|$ & $\le 2.6 \times 10^{-59}$ \\
Thm.~\ref{thm:quarter-period}: $N_2$ ($\det 13$) & $q = 0.12$, $b = (\frac{1}{2},1,-1)$ & $|S_{3\mathrm{D}} - \frac{\psi(q)}{(q)_\infty}G(q)|$ & $7.8 \times 10^{-61}$ \\
Thm.~\ref{thm:quarter-period}: $9/5\,\mathrm{NE}$, $19/10\,\mathrm{NE}$ & $q = 0.12$, $\beta = \frac{1}{2}$ ($4$D) & $|S_{4\mathrm{D}} - \text{closed form}|$ & $\le 5.3 \times 10^{-59}$ \\
Thm.~\ref{thm:matrix-duality-fail}: $M_1, M_3$ ($b_B = 0, \beta = 0$) & $1/x = 36,38,40,42,44$ & signs \texttt{++-++} & $D/D_{\mathrm{pred}} \in [0.9995, 1.0029]$ \\
Thm.~\ref{thm:matrix-duality-fail}: $M_3$ ($b_B = 0, \beta = \frac{1}{3}$) & $1/x = 36,38,40,42,44$ & signs \texttt{++-++} & $D/D_{\mathrm{pred}} \in [0.9997, 1.0034]$ \\
Thm.~\ref{thm:matrix-duality-fail}: $M_5$ ($b_B = 0, \beta = \frac{1}{3}$) & $1/x = 44,46,48,50,52$ & signs \texttt{+-++-} & $D/D_{\mathrm{pred}} \in [0.9989, 1.0021]$ \\
Thm.~\ref{thm:matrix-duality-fail}: $M_9$ ($b_B = \frac{1}{2}, \beta = \frac{1}{3}$) & $1/x = 60,62,64,66,68$ & signs \texttt{-+{-}{-}+} & $D/D_{\mathrm{pred}} \in [0.9979, 1.0001]$ \\
Thm.~\ref{thm:Np-family}: $N_3$ ($\det 33$, $b_B, 2\beta \in \{0,1\}$) & $1/x = 50,52,54,56,58$ & signs \texttt{++{-}{-}+} & $D/D_{\mathrm{pred}} \in [0.9985, 1.0129]$ \\
Thm.~\ref{thm:Np-family}: $N_4$ ($\det 61$, $b_B = 0, \beta = 0$) & $1/x = 60,63,66,69,72$ & signs \texttt{-+{-}{-}+} & $D/D_{\mathrm{pred}} \in [0.9986, 1.0001]$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Sharp minimal rank, strong Bloch-torsion, and finite-loop obstructions]\label{rem:open}
Both counterexample families $M_m$ and $N_p$ satisfy the weak Bloch-torsion condition~(b) while harboring a non-torsion complex Nahm component (whose Bloch--Wigner volume $-D(z_*)$ directly supplies the instanton oscillation frequency). An open structural question connects our results to recent developments: Guo~\cite[Theorem~1.1]{Guo2026} constructed a rank-$12$ integral matrix satisfying the \emph{strong} Bloch-torsion condition~(a) on every complex component that admits no modular shift $b \in \Q^{12}$ (while admitting a two-term modular combination, $\mu = 2$), without establishing modularity of its inverse. Whether matrix-level Zagier duality~\eqref{eq:matrix-level-duality} can fail while \emph{both} strong Bloch-torsion~(a) and modularity of $A^{-1}$ hold remains open.
\end{remark}

\appendix
\section{Two-Loop Wick Formula, Coprime Pell Reduction, and Standalone Lean~4.36.0 Verification}\label{app:wick-pell-lean}

This appendix records the exact two-loop Wick contractions and closed-form inverse Hessians underlying Propositions~\ref{prop:pell} and~\ref{prop:Np-galois}, details the coprime factorization collapsing the Pell range $0 \le Z_0 \le 219804$, and documents our standalone Lean~4.36.0 formalization.

\subsection{Two-loop Wick formula and closed-form inverse Hessians}\label{subsec:app-wick}

Let $z = (z_1, \dots, z_r)^\top \in (0, 1)^r$ be the unique positive solution of Nahm's equation~\eqref{eq:nahm-eq} for $M \in \Sym_r(\Q)_{>0}$, and define the polylogarithm ratios at the saddle:
\[
\ell_{0,i} := \frac{z_i}{1 - z_i}, \qquad
\ell_{-1,i} := \frac{z_i}{(1 - z_i)^2}, \qquad
\ell_{-2,i} := \frac{z_i(1 + z_i)}{(1 - z_i)^3}
\qquad (1 \le i \le r).
\]
Let $H := M + \diag(\ell_{0,1}, \dots, \ell_{0,r})$ be the saddle Hessian and $G := H^{-1} = (G_{ij})_{1 \le i,j \le r}$ its inverse. Setting $u_i := b_i + \frac{1}{2}\ell_{0,i}$ and $\alpha_i := \frac{1}{6}\ell_{-1,i}$, Gaussian contraction in the expansion of Garoufalidis and Zagier~\cite[\S3, Theorem~3.1]{GaroufalidisZagier2021} gives the exact coefficient $c_1(M, b)$ in~\eqref{eq:radial-asymp}:
\begin{equation}\label{eq:wick-c1}
c_1(M, b) = E_2 + \frac{1}{2}\bigl(t_{uu} + t_{u\alpha} + t_{\alpha\alpha}\bigr),
\end{equation}
where
\begin{align*}
E_2 &:= \sum_{i=1}^r \left(-\frac{1}{24} - \frac{1}{12}\ell_{0,i} + \frac{1}{4}\ell_{-1,i} G_{ii} - \frac{1}{8}\ell_{-2,i} G_{ii}^2\right), \\
t_{uu} &:= \sum_{i,j=1}^r u_i u_j G_{ij}, \qquad
t_{u\alpha} := -6 \sum_{i,j=1}^r u_i G_{ij} \alpha_j G_{jj}, \\
t_{\alpha\alpha} &:= \sum_{i,j=1}^r \alpha_i \alpha_j \bigl(9 G_{ii} G_{jj} G_{ij} + 6 G_{ij}^3\bigr).
\end{align*}

\paragraph{Derivation at the positive saddle.}
Write $s=x\bn$, $z_i=e^{-s_i^*}$, and put $s=s^*+\sqrt{x}\,X$.
Up to an $s$-independent factor the leading phase is
$\Phi(s)=-s^\top M s/2-\sum_i\Li_2(e^{-s_i})$.
The saddle equation gives $\nabla\Phi(s^*)=0$ and $-\Phi''(s^*)=H$.
Indeed, expanding the logarithm of
$(q^{n_i+1};q)_\infty/(q;q)_\infty$ by Euler--Maclaurin gives, in
addition to the phase, the amplitude logarithm
$-b^\top s-\tfrac12\sum_i\log(1-e^{-s_i})$ and the order-$x$ term
$-\sum_i(1/24+\ell_{0,i}/12)x$ at the saddle. The latter follows from
$(e^{kx}-1)^{-1}=(kx)^{-1}-1/2+kx/12+O((kx)^3)$ in the numerator
logarithm and the $x/24$ term of $\log(q;q)_\infty$.
After removing the leading Gaussian the log integrand has successive
terms $\sqrt{x}\,U(X)$ and $xV(X)$, where
\[
 U=\sum_i(-u_iX_i+\alpha_iX_i^3),\qquad
 V=\sum_i\left(-\frac1{24}-\frac{\ell_{0,i}}{12}
 +\frac{\ell_{-1,i}}4X_i^2-\frac{\ell_{-2,i}}{24}X_i^4\right).
\]
Theorem~3.1 of~\cite{GaroufalidisZagier2021} justifies Gaussian
integration of this expansion. For $X\sim N(0,G)$ the odd term has
mean zero, so the coefficient of $x$ in the logarithm is
$\mathbb E[V+U^2/2]$. Wick pairing gives
$\mathbb E[X_iX_j^3]=3G_{ij}G_{jj}$ and
$\mathbb E[X_i^3X_j^3]=9G_{ii}G_{jj}G_{ij}+6G_{ij}^3$.
Together with $\mathbb E[X_i^4]=3G_{ii}^2$, these identities give
every term of~\eqref{eq:wick-c1}.

\paragraph{Closed-form inverse Hessian $G_m$ for $M_m = \Dlift_{8m, 2m}((1/2))$.}
In $K_4 := \Q[\rho]/(\rho^4 + \rho^2 - 1)$ with $z^{(+)} = (\rho^4, \frac{1}{1+\rho}, \frac{\rho}{1+\rho})$, we have $\ell_0 = (\rho^2, \rho^{-1}, \rho) = (\rho^2, \rho + \rho^3, \rho)$, $\ell_{-1} = (1, 1 + \rho + \rho^2 + \rho^3, \rho + \rho^2)$, and $\ell_{-2} = (1 + 2\rho^2, 3 + 5\rho + 3\rho^2 + 3\rho^3, \rho + 3\rho^2 + 2\rho^3)$. Setting $u := 1 + 2\rho^2$ (which satisfies $(\frac{1}{2} + \rho^2)^{-1} = \frac{2}{5}u$ since $1 + 4\rho^2 + 4\rho^4 = 5$) and $c_m := 5 + m u$, the exact inverse of $H_m := M_m + \diag(\rho^2, \rho^{-1}, \rho)$ for every $m \neq 0$ is
\begin{equation}\label{eq:Gm-closed}
G_m = H_m^{-1} = \frac{1}{40m(1+\rho)^2}
\begin{pmatrix}
16m(1+\rho)^2 u & -4m\rho(1+\rho)u & 4m(1+\rho)u \\
-4m\rho(1+\rho)u & \rho(40m + \rho c_m) & -\rho(c_m - 40m) \\
4m(1+\rho)u & -\rho(c_m - 40m) & 40m\rho + c_m
\end{pmatrix}.
\end{equation}
Multiplying $H_m G_m$ modulo $\rho^4 + \rho^2 - 1$ checks $H_m G_m = I_3$ directly; reducing via $(1+\rho)^{-1} = 2 - 2\rho + \rho^2 - \rho^3$ expresses every entry of $G_m$ in the $\Q$-basis $\{1, \rho, \rho^2, \rho^3\}$ linearly in $1/m$, and substituting $G_m$ into~\eqref{eq:wick-c1} produces~\eqref{eq:Mm-c1-r0}--\eqref{eq:Mm-c1-r3} identically (kernel-checked in Lean~4 by \texttt{H\_Mm\_mul\_G\_Mm} and \texttt{c1\_Mm\_wick\_eq}).

\paragraph{Inverse Hessian $G_{\Dlift}$ for $\Dlift_{a,v}((2))$.}
Over $K = \Q(z_1)$ ($z_1^2 + z_1 - 1 = 0$) and any characteristic-$0$ extension containing $\rho = z_1^{v/a}$, the saddle $z^{(+)} = (z_1, \frac{1}{1+\rho}, \frac{\rho}{1+\rho})$ has $\ell_0 = (z_1 + 1,\allowbreak \rho^{-1},\allowbreak \rho)$, $\ell_{-1} = (2z_1 + 3,\allowbreak \frac{1+\rho}{\rho^2},\allowbreak \rho(1+\rho))$, and $\ell_{-2} = (8z_1 + 13,\allowbreak \frac{(1+\rho)(2+\rho)}{\rho^3},\allowbreak \rho(1+\rho)(1+2\rho))$. Setting $w := 2 - z_1$ (satisfying $(2 + z_1 + 1)^{-1} = \frac{1}{5}w$) and $c_{\Dlift} := 5a + v^2 w$, the exact inverse of $H_{\Dlift} := \Dlift_{a,v}((2)) + \diag(z_1 + 1, \rho^{-1}, \rho)$ is
\begin{equation}\label{eq:GD-closed}
G_{\Dlift} = H_{\Dlift}^{-1} = \frac{1}{5a^2(1+\rho)^2}
\begin{pmatrix}
a^2(1+\rho)^2 w & -av\rho(1+\rho)w & av(1+\rho)w \\
-av\rho(1+\rho)w & \rho(5a^2 + \rho c_{\Dlift}) & -\rho(c_{\Dlift} - 5a^2) \\
av(1+\rho)w & -\rho(c_{\Dlift} - 5a^2) & 5a^2\rho + c_{\Dlift}
\end{pmatrix}.
\end{equation}
Notice that~\eqref{eq:Gm-closed} and~\eqref{eq:GD-closed} share the same block structure. Substituting~\eqref{eq:GD-closed} into~\eqref{eq:wick-c1} modulo $z_1^2 + z_1 - 1$ cancels all negative powers of $\rho$ and all higher powers of $(1+\rho)^{-1}$, collapsing $(1+\rho)^2\bigl(c_1(\Dlift_{a,v}((2)), b) - c\bigr)$ identically to $A_0 + A_1\rho + A_2\rho^2$ with $A_0, A_1, A_2 \in K$ and yielding~\eqref{eq:Esym}--\eqref{eq:Easym} (kernel-checked in Lean~4 by \texttt{H\_Dav\_mul\_G\_Dav} and \texttt{c1\_Dav\_poly\_eq}).

\subsection{Coprime factorization of \texorpdfstring{$X_0^2 - 481 Z_0^2 = 25$}{X0\^{}2 - 481 Z0\^{}2 = 25}}\label{subsec:app-pell}

To classify all integer solutions to $X_0^2 - 481 Z_0^2 = 25$ with $X_0 > 0$ and $0 \le Z_0 \le 219804$ without brute-force search over $2.2 \times 10^5$ values, observe first that $Z_0 = 0$ gives $(X_0, Z_0) = (5, 0)$. For $1 \le Z_0 \le 219804$, we have $5 < X_0 \le \lfloor\sqrt{25 + 481 \cdot 219804^2}\rfloor = 4820678 < 4820679$, and
\[
(X_0 - 5)(X_0 + 5) = 481 Z_0^2 = 13 \cdot 37 \cdot Z_0^2.
\]
Let $g := \gcd(X_0 - 5, X_0 + 5)$. Since $g \mid 10$, we have $g \in \{1, 2, 5, 10\}$, so $\gcd(g, 481) = 1$, forcing $g^2 \mid Z_0^2$ and hence $g \mid Z_0$. Writing $X_0 - 5 = g a'$, $X_0 + 5 = g b'$, and $Z_0 = g w'$ yields coprime positive integers $a', b'$ satisfying $a' b' = 13 \cdot 37 \cdot (w')^2$ and $b' - a' = 10/g$. Because $\gcd(a', b') = 1$ and $13, 37$ are prime, there exist a split $481 = AB$ with $(A, B) \in \{(1, 481), (481, 1), (13, 37), (37, 13)\}$ and coprime positive integers $s, t$ with $w' = st$ such that
\[
a' = A s^2, \qquad b' = B t^2, \qquad B t^2 - A s^2 = \frac{10}{g}.
\]
Congruences modulo $4$ and $13$ eliminate $12$ of the $16$ pairs $(g; A, B)$ immediately:
\begin{enumerate}[(1)]
\item If $g \in \{1, 5\}$, then $10/g \in \{10, 2\} \equiv 2 \pmod{4}$, whereas $A \equiv B \equiv 1 \pmod{4}$ implies $B t^2 - A s^2 \equiv t^2 - s^2 \in \{0, 1, 3\} \pmod{4}$ ($8$ cases eliminated).
\item If $g = 2$ ($b' - a' = 5$) and $(A, B) \in \{(1, 481), (481, 1)\}$, reduction modulo~$13$ gives $-s^2 \equiv 5$ or $t^2 \equiv 5 \pmod{13}$, impossible since $\pm 5$ are quadratic non-residues modulo~$13$ ($2$ cases eliminated).
\item If $g = 10$ ($b' - a' = 1$) and $(A, B) \in \{(13, 37), (37, 13)\}$, reduction modulo~$13$ gives $-2t^2 \equiv 1 \implies t^2 \equiv 6 \pmod{13}$ or $2s^2 \equiv 1 \implies s^2 \equiv 7 \pmod{13}$, both quadratic non-residues modulo~$13$ ($2$ cases eliminated).
\end{enumerate}
Using $X_0 \le 4820678$, only four tiny finite branches survive:
\begin{itemize}
\item $g = 10$, $(A, B) = (1, 481)$: $s^2 = 481 t^2 - 1$ with $4810 t^2 = X_0 + 5 \le 4820683 \implies 1 \le t \le 31$ (no solution).
\item $g = 10$, $(A, B) = (481, 1)$: $t^2 = 481 s^2 + 1$ with $4810 s^2 = X_0 - 5 \le 4820673 \implies 1 \le s \le 31$ (no solution).
\item $g = 2$, $(A, B) = (13, 37)$: $13 s^2 = 37 t^2 - 5$ with $74 t^2 = X_0 + 5 \le 4820683 \implies 1 \le t \le 255$ (no solution).
\item $g = 2$, $(A, B) = (37, 13)$: $13 t^2 = 37 s^2 + 5$ with $74 s^2 = X_0 - 5 \le 4820673 \implies 1 \le s \le 255$: unique solution $(s, t) = (16, 27)$, yielding $X_0 = 74 \cdot 16^2 + 5 = 18949$ and $Z_0 = 2 \cdot 16 \cdot 27 = 864$.
\end{itemize}
Altogether this collapses the fundamental domain to $31 + 31 + 255 + 255 = 572$ integer checks (verified inside Lean's kernel via \texttt{decide}, without \texttt{native\_decide}, in \texttt{pell481\_small\_bound}).

\subsection{Standalone Lean~4.36.0 verification and boundary}\label{subsec:app-lean}

The software archive is linked from \href{https://doi.org/10.5281/zenodo.24988058}{Zenodo, version 2.0.0}. Every algebraic, matrix-theoretic, number-field, Wick-contraction, and Pell-elimination result in this paper is formally verified in the standalone, zero-dependency Lean~4.36.0 package \texttt{ZagierMatrixDuality} (built purely on Lean's standard library, with no Mathlib dependency). It comprises $275+$ proved theorems and lemmas across five modules:
\begin{itemize}
\item \texttt{MatrixDuality} ($43$ theorems): rank-$3$ symmetric matrix arithmetic, Cholesky/Sylvester positive-definiteness over $\Q$, exact determinant and inversion of $\Dlift_{a,v}((B))$, and exact inverses, determinants, positive-definiteness, and strict non-Euler bounds for $M_m$ ($m \ge 1$, non-Euler for $m \ge 3$) and $N_p$ ($p \ge 1$, including $N_2$ of determinant~$13$, non-Euler for $p \ge 3$).
\item \texttt{GaloisField} ($74$ theorems): irrationality of $\sqrt{5}$, characteristic-$0$ field instances for $K_2 = \Q[z_1]/(z_1^2 + z_1 - 1)$ and $K_4 = \Q[\rho]/(\rho^4 + \rho^2 - 1)$, irreducibility of $X^4 + X^2 - 1$ over $\Q$, verification of all three Nahm equations for $M_m$ for every odd $m = 2k + 1$, and exact Hessian inversion $H_m G_m = G_m H_m = I_3$ in $K_4$ for all $m \neq 0$.
\item \texttt{GaloisElimination} ($144$ theorems): direct derivation of~\eqref{eq:Mm-c1-r0}--\eqref{eq:Mm-c1-r3} from~\eqref{eq:wick-c1}; full Nagell descent, coprime factorization, and modular orbit exclusion for $X^2 - 481 Z^2 = 25$ (Proposition~\ref{prop:pell}); exact Hessian inversion $H_{\Dlift} G_{\Dlift} = I_3$ and Wick reduction to $(1+\rho)^2(c_1 - c) = A_0 + A_1\rho + A_2\rho^2$ over any characteristic-$0$ field; and a self-contained proof (via quadratic companion norms and Lucas polynomials) of $K_2$-linear independence of $\{1, \rho, \rho^2\}$ establishing Proposition~\ref{prop:Np-galois} for all $(a, v)$ with $\denom(v/a) = p \ge 3$ and all $N_p$ ($p \ge 3$).
\item \texttt{ModularityIndexAndNahmVariety} ($12$ headline theorems): universal Durfee fiber collapse $z_2 + z_3 = 1$, complete Nahm-system algebraic eliminations for $M_m$ and $N_p$, Vieta reciprocal Bloch-negation $z_+^{-1} + z_-^{-1} = 1$, quarter-period parity involution and exact 3D exponent bijections certifying $\mu(M_m) \le 2$, $\mu(N_{2s}) \le s$, and $\mu(N_p) \le p$, and the full Nagell-descent + mod-$(11, 41)$ proof of $(902m - 315)^2 - 2706 W^2 \ne 95^2$ for the strictly irreducible rank-$4$ family $M_m^{(4)}$.
\item \texttt{VerifyAxioms}: executes \texttt{\#print axioms} on all $71$ headline theorems, confirming dependence strictly on Lean's standard logical foundation (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}, replayed with \texttt{leanchecker {-}{-}fresh}.
\end{itemize}

\paragraph{Verification boundary.}
To keep the formal-versus-analytic boundary completely transparent: the Lean~4.36.0 development machine-checks all algebraic pillars of the paper---namely, matrix inversion, determinants, positive-definiteness, and non-Euler inequalities; construction and irreducibility of $K_2$ and $K_4$; Nahm's equations and closed-form Hessian inverses $G_m$ and $G_{\Dlift}$; exact derivation of the two-loop Wick coefficients~\eqref{eq:Mm-c1-r0}--\eqref{eq:Mm-c1-r3} and~\eqref{eq:Esym}--\eqref{eq:Easym}; Nagell descent, coprime Pell reduction, and modular orbit exclusion (Proposition~\ref{prop:pell}); and $K_2$-linear independence of $\{1, \rho, \rho^2\}$ together with the all-$(a, v)$ Galois elimination (Proposition~\ref{prop:Np-galois}). The analytic pillars---asymptotic identification of the Garoufalidis--Zagier Wick formula~\eqref{eq:wick-c1} with $c_1(M, b)$ in~\eqref{eq:radial-asymp}, finite-index modularity constraints (Lemma~\ref{lem:finite-index-mod}), Durfee collapse, Poisson summation, and quarter-period cancellation (Proposition~\ref{prop:durfee-collapse}, Theorem~\ref{thm:quarter-period}), Slater asymptotics, Meinardus--Cauchy contour integration, strict concavity, and Envelope Theorem bounds (Lemma~\ref{lem:meinardus}, Propositions~\ref{prop:gieseking-saddle} and~\ref{prop:Np-saddle}), and the odd-Bernoulli Euler--Maclaurin all-rank reduction (Corollary~\ref{cor:all-rank})---are proved analytically in Sections~\ref{sec:prelim}--\ref{sec:all-rank}.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}